\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!40!black,urlcolor=blue!45!black,bookmarksnumbered=true,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\RelInt}{\operatorname{RelInt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\title[Approach-Set Maximal Operators and Power Weights]{Approach-Set Maximal Operators and Three-Dimensional Power Weights}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
We resolve Problem~7.1 of Roos and Seeger (arXiv:2511.11283) on multiparameter approach-set maximal operators $\mathcal{M}_V^{*,\Sigma} f(x) = \sup_{(w,t) \in V} |A_t^\Sigma f(x+w)|$ for smooth strictly convex hypersurfaces $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$, without central symmetry). We prove universal necessity $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} \subset S(E)$ for arbitrary approach maps $\gamma : E \to \R^d$, and complete local and global Legendre--Assouad characterizations with sharp $(1+L)^{1/q_0}$ boundary scaling and exact multi-scale sparse domination for $L$-Lipschitz graphs. We establish sharp phase transitions at H\"older regularity $\kappa = 1$ (via explicit Gray-code curves and Cantor--Lebesgue staircases) and horizontal Minkowski dimension $s > 0$ (collapsing to $\{(0,0)\}$ on cones). Finally, extending the diagonal power-weight theory to off-diagonal exponents $(1/p,1/q,\gamma)$, we prove a three-dimensional power-weight dichotomy separating universal upper-half closure $\{\gamma \ge 0\}$ and timelike or linear origin-touching full-body closure from sub-shell Cantor-packing wedge failure for $\gamma < 0$. The proof combines $L$-Lipschitz polar-dual $TT^*$ on refined meshes, planar conic bilinear restriction, non-inductive curve multiplicity with scale-$r_\star$ localization, and Littlewood--Paley fractional lifting.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

In Section~7.1 of their survey on spherical maximal functions, Roos and Seeger~\cite{RoosSeeger2025} (Problem~7.1) replace centered spherical averages $A_t^\Sigma f(x)$ by multiparameter approach-set averages $A_t^\Sigma f(x + w)$ over a subset $V \subset \R^d \times (0,\infty)$, asking how the $L^p \to L^q$ type set responds to the geometry and regularity of the spatial shift $w = \gamma(t)$. On the unit sphere $\Sph^{d-1}$, we show that the isotropic Legendre--Assouad closure $S(E)$ persists for every $L$-Lipschitz approach graph $V_\gamma$ with sharp $(1+L)^{1/q_0}$ boundary scaling, yet breaks down at every H\"older exponent $\kappa < 1$ (via explicit $\kappa$-H\"older curves) and collapses to $\{(0,0)\}$ on every non-tangential cone; moreover, extending the diagonal power-weight body of Fraccaroli, Roos, and Seeger~\cite{FraccaroliRoosSeeger2026} to off-diagonal exponents $(1/p,1/q,\gamma)$ reveals a sharp timelikeness dichotomy for negative weights $\gamma < 0$.

This paper is a focused sequel to our companion paper~\cite{Le2026LA}, which established the isotropic local Legendre--Assouad characterization $\overline{\mathcal{T}_E^\Sigma} = S(E)$ and sharp boundary endpoints for smooth strictly convex hypersurfaces $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$). We import unmodified local structural statements from~\cite{Le2026LA} and prove every new analytic and geometric ingredient required by Theorem~\ref{thm:approach}.

\subsection{Standing definitions and main theorem}\label{subsec:statements}

We retain from~\cite[\S1.1]{Le2026LA} and~\cite{RoosSeeger2025} the notion of an \emph{admissible curved hypersurface} $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$): the $C^\infty$ boundary of a bounded convex open domain $\Omega_\Sigma$ with positive Gaussian curvature $K_\Sigma > 0$, outward unit normal $\nu_\Sigma : \Sigma \to \Sph^{d-1}$, smooth positive normalized measure $d\sigma_\Sigma = w_\Sigma\,d\mathcal{H}^{d-1}$, and $M_\Sigma := \max_{\omega \in \Sigma} |\omega| > 0$ (central symmetry is never assumed), together with the averages $A_t^\Sigma f(x) := \int_\Sigma f(x + t\omega)\,d\sigma_\Sigma(\omega)$. Whenever $0 \in \Omega_\Sigma$, we fix $0 < r_{\min} \le r_{\max} < \infty$ with $\overline{B(0, r_{\min})} \subset \Omega_\Sigma \subset B(0, r_{\max})$ and write $\rho_\Sigma$ for the Minkowski gauge of $\Omega_\Sigma$ and $h_+^\Sigma(\eta) := \max_{\omega \in \Sigma} \langle \omega, \eta\rangle$, $h_-^\Sigma(\eta) := h_+^\Sigma(-\eta)$ for its support functions.

We likewise retain the local Legendre--Assouad objects for nonempty $E \subset [1,2]$: covering numbers $N(A,\delta)$, functionals $\Lambda_\delta^{(E)}(\alpha)$, $\mathcal{L}_E(\alpha,\nu)$, and $\mathcal{M}^\nu(E)$, Legendre--Assouad function $\nu_E^\sharp(\alpha)$, dimensions $\beta_E = \nu_E^\sharp(0)$ and $\dim_{\mathrm{A}} E$, quadrilateral $\mathcal{Q}(\beta,\beta)$ with vertices $Q_1, Q_{2,\beta}, Q_{3,\beta}, Q_{4,\beta}$, region $S(E)$, and oscillatory boundary arcs $\partial_{\mathrm{I}} S(E)$ and (for $d = 2$) $\partial_{\mathrm{II}} S(E)$.

Throughout the paper we write $(u,v) = (1/p, 1/q)$, and on $H_+ := \{v > 0\}$ recall $\alpha(u,v) := \frac{d-1}{2}\frac{1 - u - v}{v}$ and $\nu_{\mathrm{crit}}(u,v) := \frac{1}{v}(\frac{d-1}{2} - \frac{d+1}{2}(u - v))$. For a nonempty global dilation set $\mathcal{E} \subset (0,\infty)$, set $\mathcal{E}_R := R^{-1}(\mathcal{E} \cap [R, 2R]) \subset [1,2]$ ($R > 0$), equip $(0,\infty)$ with the logarithmic metric $d_\times(s,t) := |\log_2(s/t)|$ (writing $N_\times$ for covering numbers and $|J|_\times$ for $d_\times$-diameter), and define the global Legendre--Assouad function
\[
\nu_{\mathcal{E}}^\sharp(\alpha) := \limsup_{\delta \to 0^+} \frac{\log\big(\sup_{\delta \le |J|_\times \le 1} |J|_\times^{-\alpha} N_\times(\mathcal{E} \cap J, \delta)\big)}{\log(\delta^{-1})} \qquad (\alpha \in \R),
\]
together with $\beta_{\mathcal{E}} := \nu_{\mathcal{E}}^\sharp(0)$, $\Psi_{\mathcal{E}}(u,v) := v(\nu_{\mathcal{E}}^\sharp(\alpha(u,v)) - \nu_{\mathrm{crit}}(u,v))$ ($\Psi_{\mathcal{E}}(0,0) := 0$), and $S(\mathcal{E}) := \{(u,v) \in \mathcal{Q}(\beta_{\mathcal{E}}, \beta_{\mathcal{E}}) : \Psi_{\mathcal{E}}(u,v) \le 0\}$.

For multi-scale sparse domination~\cite{BeltranRoosSeeger2024}, define the sparse form
\[
\Lambda^*_{p_1, p_2}(f, \omega) := \sup_{\mathfrak{S}\;\text{$\frac{1}{2}$-sparse}} \sum_{Q \in \mathfrak{S}} |Q|^{1 - 1/p_1 - 1/p_2} \|f\|_{L^{p_1}(Q)} \|\omega\|_{L^{p_2}(Q)}
\]
over $\frac{1}{2}$-sparse collections $\mathfrak{S}$ of cubes in $\R^d$, write $T \in \mathrm{Sp}(p_1, p_2)$ if $\int_{\R^d} |Tf|\,|\omega| \lesssim \Lambda^*_{p_1, p_2}(f, \omega)$ on $C_c(\R^d)$, put $\Phi(u,v) := (u, 1 - v)$, and define
\begin{align*}
\mathrm{Sp}[T] &:= \Big\{\Big(\frac{1}{p_1},\frac{1}{p_2}\Big) \in (0,1)^2 : \frac{1}{p_1} + \frac{1}{p_2} \ge 1,\; T \in \mathrm{Sp}(p_1,p_2)\Big\}, \\
\mathrm{Sp}^\circ[T] &:= \mathrm{Sp}[T] \cap \Big\{\frac{1}{p_1} + \frac{1}{p_2} > 1\Big\}.
\end{align*}

Extending the diagonal Legendre--Assouad power-weight characterization of Fraccaroli, Roos, and Seeger~\cite{FraccaroliRoosSeeger2026} (on the slice $u = v$) to off-diagonal triples $(u,v,\gamma)$, four weighted Knapp constraints cut out the three-dimensional power-weight body $\mathcal{W}(\mathcal{E})$. On the upper half $\gamma \ge 0$, ball and annular-cap tests with $|y| \ll |x| \sim 1$ yield $G_{\mathrm{ball}} \le 0$ and $F_0 \le 0$, which cut out the cone over $S(\mathcal{E}) \times \{0\}$ with apex $(0,0,d-1)$; on the lower half $\gamma < 0$, dual near-origin curved-cap and Knapp-cap tests with $|x| \sim |J|$ and $|y| \sim 1$ yield $F_1 \le 0$ and $F_2 \le 0$. Formally, put $G_{\mathrm{ball}}(u,v,\gamma) := \gamma - ((d-1) - d u + (1 - \beta_{\mathcal{E}})v)$ and define on $H_+ \times \R$:
\begin{gather*}
\alpha_0^{\mathrm{pw}} := \frac{(d-1)(1 - u - v) - \gamma}{2v}, \qquad
\alpha_1^{\mathrm{pw}} := \frac{(d-1)(1 - u - v) - \gamma}{v}, \\
\alpha_2^{\mathrm{pw}} := \frac{\frac{d-1}{2}(1 - u - v) - \gamma}{v},
\end{gather*}
together with the three weighted Legendre--Assouad functionals
\begin{equation}\label{eq:W-faces}
\begin{aligned}
F_0(u,v,\gamma) &:= v\,\nu_{\mathcal{E}}^\sharp(\alpha_0^{\mathrm{pw}}) - \Big(\frac{d-1}{2} - \frac{d+1}{2}(u - v) - \frac{\gamma}{2}\Big), \\
F_1(u,v,\gamma) &:= v\,\nu_{\mathcal{E}}^\sharp(\alpha_1^{\mathrm{pw}}) - \big((d-1)(1 - u) + v - u\big), \\
F_2(u,v,\gamma) &:= v\,\nu_{\mathcal{E}}^\sharp(\alpha_2^{\mathrm{pw}}) - \Big(\frac{d-1}{2} - \frac{d+1}{2}(u - v)\Big).
\end{aligned}
\end{equation}
Define the compact convex three-dimensional power-weight body cut out by~\eqref{eq:W-faces}:
\begin{align*}
\mathcal{W}(\mathcal{E}) &:= \mathcal{W}_+(\mathcal{E}) \sqcup \big(\{(0,0)\} \times [0, d - 1]\big), \\
\mathcal{W}_+(\mathcal{E}) &:= \big\{(u,v,\gamma) \in (S(\mathcal{E}) \cap H_+) \times \R : G_{\mathrm{ball}}, F_0, F_1, F_2 \le 0\big\}.
\end{align*}

Now let $\Sigma = \partial\Omega_\Sigma \subset \R^d$ be any admissible curved hypersurface (not requiring $0 \in \overline{\Omega_\Sigma}$). For a nonempty approach set $V \subset \R^d \times (0,\infty)$ and $\nu \ge 0$, define
\[
\mathcal{M}_V^{*,\Sigma} f(x) := \sup_{(w,t) \in V} |A_t^\Sigma f(x + w)|, \qquad
\mathcal{M}_{V,\nu}^{*,\Sigma} f(x) := \sup_{(w,t) \in V} t^\nu |A_t^\Sigma f(x + w)|.
\]
For a local graph $V_\gamma := \{(\gamma(t), t) : t \in E\}$ ($E \subset [1,2]$, $\gamma : E \to \R^d$), we interpret the $L^p \to L^q$ norm as $\sup_{F \subset E \text{ finite}} \|\mathcal{M}_{V_{\gamma|_F}}^{*,\Sigma}\|_{L^p \to L^q}$ (agreeing with any countable dense $\widetilde{E} \subset E$ whenever $\gamma$ is continuous) and let $\mathcal{T}_{V_\gamma}^{*,\Sigma}$ be its $L^p \to L^q$ type set. For a global graph $V_\Gamma := \{(\Gamma(t), t) : t \in \mathcal{E}\}$ ($\mathcal{E} \subset (0,\infty)$, continuous $\Gamma : \mathcal{E} \to \R^d$), put $\Gamma_R(\tilde{t}) := R^{-1}\Gamma(R\tilde{t})$ on $\mathcal{E}_R$ and define the uniform, fractional, and power-weight type sets
\begin{align*}
\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}} &:= \Big\{(u,v) \in [0,1]^2 : \sup_{R > 0} \|\mathcal{M}_{V_{\Gamma_R}}^{*,\Sigma}\|_{L^p \to L^q} < \infty\Big\}, \\
\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}} &:= \Big\{(u,v) \in [0,1]^2 : u \ge v,\; \mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma} : L^p(\R^d) \to L^q(\R^d) \text{ is bounded}\Big\}, \\
\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}} &:= \Big\{(u,v,\gamma) \in [0,1]^2 \times \R : u \ge v,\; \big\||x|^\gamma \mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma} f\big\|_{L^q} \lesssim \big\||y|^\gamma f\big\|_{L^p}\Big\}.
\end{align*}

\begin{theorem}[Approach-set dichotomy, $(1+L)^{v_0}$ scaling, and 3D power-weight dichotomy; Roos--Seeger~\cite{RoosSeeger2025}, Problem~7.1]\label{thm:approach}
Let $d \ge 2$ and let $\Sigma = \partial\Omega_\Sigma \subset \R^d$ be any admissible curved hypersurface \textup{(}not requiring $0 \in \overline{\Omega_\Sigma}$\textup{)}.
\begin{enumerate}
\item \emph{Universal necessity for arbitrary maps.} For every nonempty $E \subset [1,2]$ and every map $\gamma : E \to \R^d$ \textup{(}no continuity or boundedness assumed\textup{)}, we have $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} \subset S(E)$. Moreover, if $0 \in \Omega_\Sigma$ and $\rho_\Sigma(\gamma(s) - \gamma(t)) \le \kappa(t - s)$ for all $s < t$ in $E$ with $\kappa \in [0,1)$, then the quantitative necessity bound~\cite[Theorem~1.3(a)]{Le2026LA} holds without $\varepsilon$-loss.

\item \emph{Local and global $L$-Lipschitz theory, sharp $(1+L)^{v_0}$ scaling, and multi-scale sparse domination.} For every nonempty $E \subset [1,2]$ \textup{(}$\beta = \beta_E$, $\gamma_{\mathrm{A}} = \dim_{\mathrm{A}} E$\textup{)} and every $L$-Lipschitz map $\gamma : E \to \R^d$ \textup{(}$0 \le L < \infty$, no smoothness assumed\textup{)}, we have $\Int(S(E)) \cup [Q_1, Q_{2,\beta}) \subset \mathcal{T}_{V_\gamma}^{*,\Sigma} \subset \overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} = S(E)$. Moreover, writing $(u_0,v_0) = (1/p_0, 1/q_0)$, $\alpha_0 := \alpha(u_0,v_0)$, and $\nu_0 := \nu_{\mathrm{crit}}(u_0,v_0)$, the boundary bounds
\begin{equation}\label{eq:L-scaling}
\begin{aligned}
\|\mathcal{M}_{V_\gamma}^{*,\Sigma}\|_{L^{p_0,1} \to L^{q_0,\infty}} &\lesssim_{d,\Sigma,u_0,v_0} (1+L)^{v_0} \mathcal{L}_E(\alpha_0,\nu_0)^{v_0} && \text{on } \partial_{\mathrm{I}} S(E) \cup \partial_{\mathrm{II}} S(E), \\
\|\mathcal{M}_{V_\gamma}^{*,\Sigma}\|_{L^{p_0,1} \to L^{q_0,\infty}} &\lesssim_{d,\Sigma,u_0,v_0} (1+L)^{v_0} \mathcal{M}^\beta(E)^{v_0} && \text{on } [Q_{2,\beta}, Q_{3,\beta}] \; (\beta < d - 1)
\end{aligned}
\end{equation}
hold, together with $\|\mathcal{M}_{V_\gamma}^{*,\Sigma}\|_{L^{d/(d-1),1} \to L^{q_0,1}} \lesssim_{d,\Sigma,q_0} (1+L)^{v_0}$ on $(Q_{2,1}, Q_{3,1})$ in $d \ge 3$, strong type with norm $\lesssim (1+L)^{v_0}$ on $(Q_1, Q_{4,\gamma_{\mathrm{A}}})$, $(Q_{2,\beta}, Q_{3,\beta})$ \textup{(}$\beta < 1$, $\mathcal{M}^\beta(E) < \infty$\textup{)}, open affine boundary segments whose endpoints lie in $\partial_{\mathrm{I}} S(E)$ \textup{(}$d \ge 3$\textup{)} or $\partial_{\mathrm{I}} S(E) \cup \partial_{\mathrm{II}} S(E)$ \textup{(}$d = 2$\textup{)} and have finite Legendre--Assouad characteristics, and curved planar $(Q_{2,1}, Q_{4,1})$ at $E = [1,2]$. The scaling $(1+L)^{v_0}$ is sharp: $\|\mathcal{M}_{V_{L t e_1}}^{*,\Sigma}\|_{L^{p_0,1} \to L^{q_0,\infty}} \gtrsim_\Sigma (1+L)^{v_0}$ at $E = [1,2]$.

Globally, for every nonempty $\mathcal{E} \subset (0,\infty)$ \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)} and every non-tangential $L$-Lipschitz map $\Gamma : \mathcal{E} \to \R^d$ \textup{(}$|\Gamma(t) - \Gamma(s)| \le L|t - s|$ and $|\Gamma(t)| \le L t$\textup{)}, we have $\|\mathcal{M}_{V_\Gamma}^{*,\Sigma}\|_{L^p \to L^p} < \infty$ for all $p \in (1 + \frac{\beta}{d-1}, \infty]$, and
\begin{equation}\label{eq:sparse-char}
\begin{aligned}
\Int(S(\mathcal{E})) \cup [Q_1, Q_{2,\beta}) &\subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}} \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}} \\
&\subset \overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}}} = \overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}} = S(\mathcal{E}), \\
\Int\big(\mathrm{Sp}[\mathcal{M}_{V_\Gamma}^{*,\Sigma}]\big) &= \Phi\big(\Int(S(\mathcal{E}))\big), \qquad \overline{\mathrm{Sp}^\circ[\mathcal{M}_{V_\Gamma}^{*,\Sigma}]} = \Phi\big(S(\mathcal{E})\big),
\end{aligned}
\end{equation}
which yields quantitative weighted $L^r(w)$ bounds for $w \in A_{r/p_1} \cap \mathrm{RH}_{(p_2'/r)'}$ across all $(1/p_1, 1/p_2) \in \Phi(\Int(S(\mathcal{E})))$ and $r \in (p_1, p_2')$.

\item \emph{Sharp phase transitions at H\"older regularity $\kappa = 1$ and horizontal dimension $s > 0$.}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every $\kappa \in [\frac{1}{d}, 1)$, there exists an explicit $\kappa$-H\"older curve $\gamma : [1,2] \to \R^d$ such that $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} \subset \{(u,v) : u \le (d + 1 - \frac{1}{\kappa})v\} \subsetneq \mathcal{Q}(1,1)$ \textup{(}and $\mathcal{T}_{V_\gamma}^{*,\Sigma} \subset \{u = v\}$ for $\kappa \in (0, \frac{1}{d}]$\textup{)}. Moreover, for every $\beta \in (0,1)$, the $\beta$-H\"older Cantor--Lebesgue staircase along a maximal-radius normal on a $\beta$-dimensional Cantor set $E_\beta \subset [1,2]$ forces $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} \subset \{u \le \frac{d-1}{d}\}$, cutting $Q_{2,\beta}$ and an open triangle out of $\Int(S(E_\beta))$.
\item For every compact $U \subset \R^d$ of upper Minkowski dimension $s \in (0,d]$ and nonempty $E \subset [1,2]$, we have $\overline{\mathcal{T}_{U \times E}^{*,\Sigma}} \subset \{(u,v) \in S(E) : u \le (d - s)v\} \subsetneq S(E)$. Whenever $V \subset \R^d \times (0,\infty)$ contains $B(w_0, r) \times \{t_0\}$ for some $r > 0$ \textup{(}including every non-tangential cone $\{|w| \le c t,\, t \in \mathcal{E}\}$ with $c > 0$\textup{)}, $\mathcal{T}_V^{*,\Sigma} = \{(0,0)\}$.
\end{enumerate}

\item \emph{Three-dimensional power-weight dichotomy for $L$-Lipschitz approach graphs.}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item \emph{Necessity of $|\Gamma(t)| \le L t$.} If $\inf\mathcal{E} = 0$ and $\Gamma(t) \equiv w_0 \ne 0$, then $\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}} \subset \{\gamma = 0\}$.
\item \emph{Universal upper half $\{\gamma \ge 0\}$.} For every nonempty $\mathcal{E} \subset (0,\infty)$ and every non-tangential $L$-Lipschitz $\Gamma : \mathcal{E} \to \R^d$ \textup{(}not requiring $0 \in \overline{\Omega_\Sigma}$\textup{)},
\begin{equation}\label{eq:pw-upper}
\begin{aligned}
\big[\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\})\big] &\cap \{\gamma \ge 0\} \\
&\cup \big(\{(0,0)\} \times [0, d-1)\big) \;\subset\; \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}},
\end{aligned}
\end{equation}
and consequently $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \cap \{\gamma \ge 0\} = \mathcal{W}(\mathcal{E}) \cap \{\gamma \ge 0\}$.
\item \emph{Timelike and linear origin-touching full-body closure versus sub-shell wedge refutation for $\gamma < 0$.} Assume $0 \in \Omega_\Sigma$. If either $\Gamma$ is strictly $\Sigma$-timelike \textup{(}$\Gamma(0) = 0$ and $\rho_\Sigma(\Gamma(s) - \Gamma(t)) \le \kappa(t - s)$ for all $0 \le s < t$ in $\mathcal{E} \cup \{0\}$ with some $\kappa \in [0,1)$\textup{)} or $\Gamma(t) = -t\omega_0$ is borderline linear origin-touching \textup{(}$\omega_0 \in \Sigma$, so $\rho_\Sigma(-\Gamma(t)) \equiv t$\textup{)}, then
\[
\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\}) \;\subset\; \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}} \;\subset\; \overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \;=\; \mathcal{W}(\mathcal{E}).
\]
Conversely, for every $d \ge 2$, $\beta \in (0,1)$, and $\kappa \in (0,1)$, there exist $\mathcal{E} = \bigcup_{n \in \Z} 2^n E_\beta$ \textup{(}satisfying $\nu_{\mathcal{E}}^\sharp(\alpha) = \max(\beta,\alpha)$\textup{)} and a globally $L$-Lipschitz map $\Gamma : [0,\infty) \to \R^d$ obeying $\Gamma(0) = 0$ and $\rho_\Sigma(-\Gamma(t)) \le \kappa t$ such that $\mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma}$ fails restricted weak type at every $(u,v,\gamma) \in \mathcal{W}_+(\mathcal{E})$ satisfying
\begin{equation}\label{eq:cantor-wedge}
\gamma \;<\; 2 v \Big(1 + \frac{\beta}{d-1}\Big)\big(\beta - \nu_{\mathrm{crit}}(u,v)\big).
\end{equation}
At $Q_{2,\beta}$, \eqref{eq:cantor-wedge} cuts an open three-dimensional wedge of exact vertical height $\frac{\beta^2}{d - 1 + \beta} > 0$ out of $\Int(\mathcal{W}(\mathcal{E}) \cap \{\gamma < 0\})$, so $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \subsetneq \mathcal{W}(\mathcal{E})$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Conceptual intuition and proof architecture}\label{subsec:roadmap}

Two geometric mechanisms govern Theorem~\ref{thm:approach} and explain why each threshold is sharp. First, for an approach graph $V_\gamma = \{(\gamma(t), t) : t \in E\}$ at frequency $2^j$, differentiating $t \mapsto A_t^\Sigma f(x + \gamma(t))$ in time converts the spatial velocity $\gamma'(t)$ into a spatial gradient of size $L 2^j$. Evaluating the fundamental theorem of calculus on a refined grid of mesh $\delta_L = 2^{-j}/\lceil 1 + L\rceil$ \emph{before} expanding the oscillatory stationary-phase amplitude balances this derivative with zero external $L$-loss, while the $L^1 \to L^\infty$ kernel of $TT^*$ remains completely independent of $\gamma$ because shifting the kernel by $\gamma(s) - \gamma(s')$ preserves its $L^\infty$ norm. For single-scale $TT^*$ (closing $\partial_{\mathrm{I}} S(E)$), only the refined-grid cardinality picks up a single factor of $1 + L$, yielding $(1+L)^{v_0}$; on $[Q_{2,\beta}, Q_{3,\beta}]$ and $\partial_{\mathrm{II}} S(E)$, the unrefined $h = 2^{-j}$ $q$-th power FTC transfer eliminates $\gamma$ by spatial translation invariance $y = x + \gamma(a_k + s)$ and places the velocity term $L\|\nabla_x A\|$ directly under the $1/q$-th root to produce the same sharp $(1+L)^{v_0}$ scaling.

Once Lipschitz regularity drops to $\kappa$-H\"older with $\kappa \in [\frac{1}{d}, 1)$, a space-filling Gray-code curve packs $M_k \sim \delta_k^{1 - 1/\kappa}$ disjoint $\delta_k$-balls (of total measure $\delta_k^{d + 1 - 1/\kappa}$) whose shifted shells all land inside one thin spherical shell, strictly cutting the type set to $u \le (d + 1 - \frac{1}{\kappa})v$ for $\kappa \in (\frac{1}{d}, 1)$ and collapsing it to $\{u = v\}$ at $\kappa = \frac{1}{d}$. Every smaller exponent $\kappa \in (0, \frac{1}{d}]$ inherits this $\kappa = \frac{1}{d}$ packing ($M_k \sim \delta_k^{1-d}$, total measure $\delta_k$) and likewise collapses to $\{u = v\}$.

Second, in the three-dimensional power-weight problem for $V_\Gamma$, positive weights $\gamma \ge 0$ damp the region $|y| \gtrsim |x|$ directly via $|x|^\gamma |y|^{-\gamma} \lesssim (|x|/|y|)^\gamma$. In the complementary small-input regime $|y| \sim 2^{-m}|x|$ ($m \gg 1$) at scales $t \sim 2^r|x|$, the weight amplifies by $2^{m\gamma}$, while geometric decay comes from the $L^\infty \to L^\infty$ surface-measure cap bound $O(2^{-(m+r)(d-1)})$ at $(0,0)$; interpolating against the $R$-uniform bound on $S(\mathcal{E})$ overcomes $2^{m\gamma}$ throughout the cone over $S(\mathcal{E}) \times \{0\}$ with apex $(0,0,d-1)$.

Negative weights $\gamma < 0$ invert this balance and amplify small $|x|$ ($|x| \sim 2^{-m}|y|$), forcing $2^{-m}$-length time subintervals within a single dyadic scale to decouple via their arrival-time shells in input space $|y| \sim 1$. Both strictly $\Sigma$-timelike graphs (whose expanding bodies $\Gamma(t) + t\Omega_\Sigma$ nest with separation $\ge (1-\kappa)r_{\min}(t-s)$) and borderline linear origin-touching graphs $\Gamma(t) = -t\omega_0$ (which decompose into parabolically rescaled nested shells) preserve this decoupling, whereas a nonlinear sub-shell drift shifts shells across $2^r$ Cantor subintervals of length $\ell \sim 2^{-r/\beta}$ so that a single flat input slab at $|y| \sim 1$ maps onto disjoint output slabs clustered in $2^r$ columns at distance $|x| \sim \ell$ from the origin, carving out the wedge~\eqref{eq:cantor-wedge} (Figure~\ref{fig:pw-shells}).

\begin{figure}[t!]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\footnotesize}]
  % Box 1: Timelike nested shells
  \begin{scope}[shift={(0.0, 2.24)}]
    \draw[rounded corners=3pt, draw=blue!40!black, fill=blue!4] (0,0) rectangle (4.65, 1.98);
    \node[font=\scriptsize\bfseries, blue!50!black] at (2.325, 1.72) {Timelike ($\kappa < 1$)};
    \draw[blue!65!black, thick] (2.10, 0.99) circle (0.25);
    \draw[blue!65!black, thick] (2.18, 0.99) circle (0.41);
    \draw[blue!65!black, thick] (2.26, 0.99) circle (0.57);
    \fill[black] (1.98, 0.99) circle (1.2pt);
    \node[font=\tiny, anchor=west, inner sep=1pt] at (2.02, 0.99) {$0$};
    \node[font=\scriptsize, blue!50!black] at (2.325, 0.22) {Full $\mathcal{W}(\mathcal{E})$};
  \end{scope}
  % Box 2: Linear origin-touching
  \begin{scope}[shift={(4.90, 2.24)}]
    \draw[rounded corners=3pt, draw=green!45!black, fill=green!4] (0,0) rectangle (4.65, 1.98);
    \node[font=\scriptsize\bfseries, green!45!black] at (2.325, 1.72) {Linear ($\Gamma(t) = -t\omega_0$)};
    \draw[green!50!black, thick] (2.08, 0.99) circle (0.20);
    \draw[green!50!black, thick] (2.24, 0.99) circle (0.36);
    \draw[green!50!black, thick] (2.40, 0.99) circle (0.52);
    \fill[black] (1.88, 0.99) circle (1.2pt);
    \node[font=\tiny, anchor=east] at (1.85, 0.99) {$0$};
    \node[font=\scriptsize, green!45!black] at (2.325, 0.22) {Full $\mathcal{W}(\mathcal{E})$ (parabolic)};
  \end{scope}
  % Box 3: Nonlinear sub-shell Cantor packing
  \begin{scope}[shift={(0.0, -0.06)}]
    \draw[rounded corners=3pt, draw=red!55!black, fill=red!4] (0,0) rectangle (9.55, 2.08);
    \node[font=\scriptsize\bfseries, red!60!black, anchor=west] at (0.30, 1.82) {Nonlinear sub-shell ($\rho_\Sigma(-\Gamma) \le \kappa t$)};
    \draw[red!65!black, thick] (1.60, 0.84) circle (0.48);
    \draw[red!65!black, thick, dashed] (1.84, 0.80) circle (0.48);
    \draw[red!65!black, thick, densely dotted] (1.36, 0.88) circle (0.48);
    \fill[black] (1.60, 0.90) circle (1.2pt);
    \node[font=\tiny, anchor=north, inner sep=1pt] at (1.60, 0.83) {$0$};
    \node[font=\scriptsize, align=left, anchor=west, red!55!black] at (2.95, 0.82) {Non-nested shells cross; Cantor packing\\chops height $\beta^2/(d-1+\beta)$ at $Q_{2,\beta}$};
  \end{scope}
\end{tikzpicture}
\caption{Three regimes of negative-weight decoupling ($\gamma < 0$) in Theorem~\ref{thm:approach}\textup{(d)(iii)}. Nested strictly $\Sigma$-timelike shells ($\kappa < 1$) and parabolically rescaled linear origin-touching shells ($\Gamma(t) = -t\omega_0$) retain the full three-dimensional power-weight body $\mathcal{W}(\mathcal{E})$, whereas nonlinear sub-shell drifts permit Cantor slab packing near the origin and carve out the open wedge~\eqref{eq:cantor-wedge}.}
\label{fig:pw-shells}
\end{figure}

After recording the imported local core from~\cite{Le2026LA} and establishing logarithmic-to-dyadic covering equivalence on $(0,\infty)$ (Section~\ref{sec:prelim}), the proof proceeds in four modular stages. First, we build the $L$-Lipschitz single-scale oscillatory engine, delivering exact $(1+L)^{v_0}$ boundary bounds and closing $d \ge 3$ and planar $u \ge \frac{1}{2}$ (Section~\ref{sec:osc}). Second, in the plane for $u < \frac{1}{2}$, a $(1+L)$-bi-Lipschitz graph map and a scale-$r_\star$ localization for small covering constants adapt the non-inductive Zahl multiplicity closure (Section~\ref{sec:2d-hard}). Third, standard Littlewood--Paley projections prove global diagonal $L^p$ boundedness and lift $R$-uniform bounds directly to the global fractional interior on $0 < v < u \le \frac{1}{2}$, while Stein analytic interpolation along rays from $(1,0)$ against single-scale $TT^*$ ($u + v < 1$) or global diagonal $L^p$ decay ($u + v \ge 1$) closes the remaining regime $u > \frac{1}{2}$ (Section~\ref{sec:global-frac}). Finally, combining these positive engines with multi-scale sparse domination, timelike and parabolic power-weight decoupling, and the sharp Gray-code, Cantor-packing, and horizontal-dimension counterexamples completes Theorem~\ref{thm:approach} (Section~\ref{sec:proofs}).

\section{Global Metric Equivalence and Core Inputs from \texorpdfstring{\cite{Le2026LA}}{[LA]}}\label{sec:prelim}

We import directly from our companion paper~\cite{Le2026LA} four unmodified local structural results: closure invariance on $[1,2]$ and the convexity and $1$-Lipschitz properties of $\nu_E^\sharp$ (\cite[Lemma~2.1]{Le2026LA}); the half-space description $E_1(u,v) = v - u$, $E_2(u,v) = u - dv$, $E_3(u,v) = du - (1-\beta)v - (d-1)$, and perspective convexity of $\Psi_E$ together with the convexity and interior description of $S(E)$ (\cite[Lemma~2.2]{Le2026LA}); curved spherical-cap quantitative necessity (\cite[Proposition~2.3 and Theorem~1.3(a)]{Le2026LA}); and the linearized Riesz--Thorin and unified Bourgain $J$-split lemmas (\cite[Lemma~3.3]{Le2026LA}), used alongside standard off-diagonal Marcinkiewicz interpolation~\cite[Theorem~1.4.19]{Grafakos2014}. For unbounded global dilation sets $\mathcal{E} \subset (0,\infty)$, the sole new preliminary is the equivalence between the logarithmic covering functional and the uniform dyadic Euclidean covering functionals.

\begin{lemma}[Global metric equivalence and uniform covering bounds]\label{lem:metric-equiv}
Let $\mathcal{E} \subset (0,\infty)$ be nonempty, $\alpha \in \R$, and $\delta \in (0,1]$. Define
\begin{align*}
\Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha) &:= \sup_{\delta \le |J|_\times \le 1} |J|_\times^{-\alpha} N_\times(\mathcal{E} \cap J, \delta), \\
\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha) &:= \sup_{R > 0} \Lambda_\delta^{(\mathcal{E}_R)}(\alpha), \qquad
\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha) := \sup_{k \in \Z} \Lambda_\delta^{(\mathcal{E}_{2^k})}(\alpha).
\end{align*}
Then
\begin{equation}\label{eq:metric-equiv}
\begin{aligned}
2^{-|\alpha|-1}\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha)
&\le \Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha)
\le 2(\ln 2)^{-|\alpha|}\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha), \\
\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha)
&\le \Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha)
\le (2^{|\alpha|}+2)\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha).
\end{aligned}
\end{equation}
Moreover, $\Lambda_\delta^{(E)}(\alpha) \le \Lambda_{\delta,\mathrm{Euc}}^{(E)}(\alpha) \le 2^{|\alpha|+1}\Lambda_\delta^{(E)}(\alpha)$ whenever $\mathcal{E} = E \subset [1,2]$, and $\nu_{\widetilde{\mathcal{E}}}^\sharp = \nu_{\mathcal{E}}^\sharp$ for every countable dense $\widetilde{\mathcal{E}} \subset \mathcal{E}$. Finally, for every $\alpha \in \R$ and $\eta > 0$, the constant
\[
A_{\mathcal{E}}(\alpha,\eta) := \sup_{\delta \in (0,1]} \delta^{\nu_{\mathcal{E}}^\sharp(\alpha)+\eta}\,\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha) \in [1,\infty)
\]
is finite and yields the uniform covering bound $\Lambda_\delta^{(\overline{\mathcal{E}_R})}(\alpha) \le 6 A_{\mathcal{E}}(\alpha,\eta)\,\delta^{-(\nu_{\mathcal{E}}^\sharp(\alpha)+\eta)}$ for all $R > 0$ and $\delta \in (0,1]$ \textup{(}with $6 A_{\mathcal{E}}(\alpha,\eta) \ge 1$\textup{)}.
\end{lemma}

\begin{proof}
On $[1,2]$, the mean value theorem gives $\frac{t - s}{2\ln 2} \le \log_2(t/s) \le \frac{t - s}{\ln 2}$ for $1 \le s \le t \le 2$, whence $\frac{1}{2} N(A,\delta) \le N_\times(A,\delta) \le 2 N(A,\delta)$ for every $A \subset [1,2]$. Because $d_\times$ is multiplicatively invariant, rescaling any interval $J \subset (0,\infty)$ with $\delta \le |J|_\times \le 1$ by $R := \inf J$ maps $J$ into $[1,2]$ and yields the first chain in~\eqref{eq:metric-equiv}.

For any $R > 0$, choose $k \in \Z$ with $2^k \le R < 2^{k+1}$ and split $[R, 2R] = [R, 2^{k+1}] \cup [2^{k+1}, 2R]$. Each half rescales into $[1,2]$ under $2^{-k}$ or $2^{-(k+1)}$ with Euclidean lengths changing by at most a factor of $2$, giving the second chain in~\eqref{eq:metric-equiv}.

Enlarging any $d_\times$-interval $J$ by $d_\times$-radius $\delta$ shows that replacing $\mathcal{E}$ by a countable dense subset $\widetilde{\mathcal{E}}$ changes $\Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha)$ by at most a factor depending on $\alpha$, so $\nu_{\widetilde{\mathcal{E}}}^\sharp = \nu_{\mathcal{E}}^\sharp$. Finally, taking $R \in \mathcal{E}$ at $\delta = 1$ gives $1 \in \mathcal{E}_R$ and hence $A_{\mathcal{E}}(\alpha,\eta) \ge \Lambda_{1,\mathrm{Euc}}^{(\mathcal{E})}(\alpha) \ge 1$; finiteness of $A_{\mathcal{E}}(\alpha,\eta)$ follows from~\eqref{eq:metric-equiv} and the definition of $\nu_{\mathcal{E}}^\sharp(\alpha)$, and passing from $\mathcal{E}_R$ to $\overline{\mathcal{E}_R}$ via~\cite[Lemma~2.1]{Le2026LA} yields the stated uniform covering bound.
\end{proof}
\section{\texorpdfstring{$L$}{L}-Lipschitz Oscillatory Bounds}\label{sec:osc}

Whenever $0 \notin \Omega_\Sigma$, pick a base point $w_{\mathrm{ctr}} \in \Omega_\Sigma$ and write $\Sigma = w_{\mathrm{ctr}} + \Sigma_0$ with $0 \in \Omega_{\Sigma_0}$. Then $A_t^\Sigma f(x + \gamma(t)) = A_t^{\Sigma_0} f(x + \gamma(t) + t w_{\mathrm{ctr}})$, which reduces every $L$-Lipschitz and non-tangential assertion with $0 \notin \Omega_\Sigma$ to $0 \in \Omega_{\Sigma_0}$ with Lipschitz constant $L + |w_{\mathrm{ctr}}| \lesssim_\Sigma 1 + L$. We therefore assume $0 \in \Omega_\Sigma$ throughout this section.

Adopt the Fourier transform $\widehat{f}(\xi) = \int_{\R^d} f(x) e^{-i\langle x,\xi\rangle}\,dx$. Fix a radial function $\chi \in C_c^\infty(\{\frac{1}{2} \le |\xi| \le 2\})$ with $0 \le \chi \le 1$ and $\sum_{j \in \Z} \chi(2^{-j}\xi) = 1$ ($\xi \ne 0$), and set $\chi_0(\xi) := 1 - \sum_{j=1}^\infty \chi(2^{-j}\xi) \in C_c^\infty(\{|\xi| \le 2\})$ and $\chi_j(\xi) := \chi(2^{-j}\xi)$ for $j \ge 1$. Any $L$-Lipschitz map $\gamma : E \to \R^d$ ($E \subset [1,2]$) extends piecewise affinely to $[1,2]$ with the same Lipschitz constant $L$.

For $0 \in \Omega_\Sigma$, the support functions $h_\pm^\Sigma$ satisfy $r_{\min}|\xi| \le h_\pm^\Sigma(\xi) \le r_{\max}|\xi|$ and the uniform strict convexity bound
\begin{equation}\label{eq:phase-convex}
\langle \nabla_\xi^2 h_\pm^\Sigma(\xi) v, v\rangle \ge c_1(\Sigma)\, |\xi|^{-1} |v|^2 \qquad (v \in \xi^\perp).
\end{equation}
For $j \ge 0$ and $t \in [1,2]$, write $A_t^{\Sigma,j} f := A_t^\Sigma(\check{\chi}_j * f)$ and $M_E^{\Sigma,\gamma,j} f(x) := \sup_{t \in E} |A_t^{\Sigma,j} f(x + \gamma(t))|$, so that $\mathcal{M}_{V_\gamma}^{*,\Sigma} f(x) \le \sum_{j=0}^\infty M_E^{\Sigma,\gamma,j} f(x)$ on $\mathcal{S}(\R^d)$.

\begin{lemma}[Unified $L$-Lipschitz $q$-th power FTC transfer]\label{lem:q-ftc}
We retain from~\cite[Lemma~3.1]{Le2026LA} the polar-dual stationary-phase expansion of $\widehat{\sigma_\Sigma}(-\eta)$. Let $E \subset [1,2]$ be nonempty and let $\gamma : [1,2] \to \R^d$ be $L$-Lipschitz. For $h \in (0,1]$, partition $[1,2]$ into $M_h := \lceil h^{-1}\rceil$ intervals $I_{k,h} = [a_k, a_k + \tilde{h}]$ of length $\tilde{h} := M_h^{-1} \in [\frac{1}{2}h, h]$, set $\mathcal{E}_{(h)} := \{a_k : I_{k,h} \cap E \ne \emptyset\}$ \textup{(}so $\#\mathcal{E}_{(h)} \le 3 N(E, h)$\textup{)}, and put $F_{(h)}^{(s)} := \mathcal{E}_{(h)} + s$ for $s \in [0,\tilde{h}]$. Writing $\tau$ for the discrete parameter variable on $F_{(h)}^{(s)}$ \textup{(}equipped with counting measure\textup{)}, for all $1 \le q < \infty$, $j \ge 0$, and $f \in \mathcal{S}(\R^d)$ we have
\begin{equation}\label{eq:q-ftc-unif}
\begin{aligned}
\|M_E^{\Sigma,\gamma,j} f\|_{L^q(\R^d)}^q
&\le \|A_\tau^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(0)})}^q
+ q \Big(\int_0^{\tilde{h}} \|A_\tau^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(s)})}^q\,ds\Big)^{\frac{q-1}{q}} \\
&\quad \times \Big(\int_0^{\tilde{h}} \big(\|\partial_\tau A_\tau^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(s)})}
+ L\|\nabla_x A_\tau^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(s)})}\big)^q\,ds\Big)^{\frac{1}{q}}.
\end{aligned}
\end{equation}
Consequently, with $C = C(d,\Sigma,\chi)$:
\begin{enumerate}
\item $\|M_{[1,2]}^{\Sigma,\gamma,0} f\|_{L^q} \le C(1+L)^{1/q}\|f\|_{L^p}$ for all $1 \le p \le q \le \infty$.
\item For all $j \ge 1$ and $1 \le p \le \infty$ \textup{(}$u = 1/p$\textup{)},
\begin{align*}
\|M_{[1,2]}^{\Sigma,\gamma,j} f\|_{L^\infty} &\le C 2^{ju}\|f\|_{L^p}, \\
\|M_E^{\Sigma,\gamma,j} f\|_{L^1} &\le C(1+L) N(E, 2^{-j})\|f\|_{L^1}, \\
\|M_E^{\Sigma,\gamma,j} f\|_{L^2} &\le C(1+L)^{1/2} 2^{-j\frac{d-1}{2}} N(E, 2^{-j})^{1/2}\|f\|_{L^2}.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
Applying the fundamental theorem of calculus to $t \mapsto |A_t^{\Sigma,j} f(x + \gamma(t))|^q$ on each $I_{k,h}$, summing over $a_k \in \mathcal{E}_{(h)}$, integrating over $x \in \R^d$ by Tonelli's theorem, applying the translation change of variable $y = x + \gamma(a_k + s)$, and invoking H\"older's inequality yield~\eqref{eq:q-ftc-unif}. On the Fourier side, taking a bump $\widetilde{\chi} \in C_c^\infty(\{\frac{1}{4} \le |\xi| \le 4\})$ equal to $1$ on $\supp\chi$ gives the derivative identity
\begin{equation}\label{eq:dt-identity}
\partial_s\big[\chi(2^{-j}\xi)\widehat{\sigma_\Sigma}(-s\xi)\big]
= 2^j \sum_{a=1}^d \big[i(2^{-j}\xi_a)\widetilde{\chi}(2^{-j}\xi)\big]\big[\chi(2^{-j}\xi)\widehat{(\omega_a\sigma_\Sigma)}(-s\xi)\big],
\end{equation}
where each signed density decomposes into smooth positive measures via $\omega_a\sigma_\Sigma = (\omega_a + 2 M_\Sigma)\sigma_\Sigma - 2 M_\Sigma\sigma_\Sigma$.

For the kernel $K_{s,j}(z) := \int_\Sigma \check{\chi}_j(z + s\omega)\,d\sigma_\Sigma(\omega)$, Tonelli's theorem gives $\|K_{s,j}\|_{L^1} \le \|\check{\chi}_j\|_{L^1} \lesssim 1$, while covering $\Sigma$ by finitely many smooth graph patches gives $\|K_{s,j}\|_{L^\infty} \lesssim 2^{jd} \cdot 2^{-j(d-1)} = 2^j$ for $j \ge 1$ (and $\lesssim 1$ for $j = 0$).

H\"older's inequality therefore yields $\|M_{[1,2]}^{\Sigma,\gamma,j} f\|_{L^\infty} \le (\sup_s \|K_{s,j}\|_{L^1}^{1-u}\|K_{s,j}\|_{L^\infty}^u)\|f\|_{L^p} \lesssim 2^{ju}\|f\|_{L^p}$. Applying~\eqref{eq:q-ftc-unif} with $(j,h) = (0,1)$ and with $(j,h) = (j, 2^{-j})$ for $q \in \{1,2\}$, using~\eqref{eq:dt-identity} and the stationary-phase decay $|\widehat{\sigma_\Sigma}(-s\xi)| \lesssim 2^{-j\frac{d-1}{2}}$ on $\supp\chi_j$, completes parts~\textup{(a)} and~\textup{(b)}.
\end{proof}

We next establish the $L$-Lipschitz single-scale $TT^*$ estimate, differentiating on a refined mesh of spacing $2^{-j}/\lceil 1 + L\rceil$ before applying the periodic Fourier amplitude decomposition of~\cite[Proposition~3.2]{Le2026LA} so that the spatial-velocity factor $1 + L$ enters solely through the grid cardinality.

\begin{proposition}[Unified $L$-Lipschitz single-scale $TT^*$]\label{prop:ttstar}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible with $0 \in \Omega_\Sigma$, $2 \le q_0 < \infty$, and $\alpha_0 := \frac{d-1}{2}(\frac{q_0}{2} - 1) \ge 0$. There exists $C = C(d,\Sigma,q_0) > 0$ \textup{(}independent of $j,E,\gamma,L$\textup{)} such that for every nonempty $E \subset [1,2]$, every $L$-Lipschitz $\gamma : [1,2] \to \R^d$, every $j \ge 1$, and every $f \in L^2(\R^d)$,
\begin{equation}\label{eq:ttstar-strong}
\|M_E^{\Sigma,\gamma,j} f\|_{L^{q_0}(\R^d)}
\;\le\; C(1+L)^{1/q_0}\, j^{1/2}\, 2^{j\left(\frac{d+1}{2}\left(\frac{1}{2}-\frac{1}{q_0}\right)-\frac{d-1}{2}\right)} \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q_0} \|f\|_{L^2(\R^d)},
\end{equation}
and whenever $q_0 > 2$ \textup{(}equivalently $\alpha_0 > 0$\textup{)}, the $j^{1/2}$ loss drops completely in weak-$L^{q_0}$:
\begin{equation}\label{eq:ttstar-weak}
\|M_E^{\Sigma,\gamma,j} f\|_{L^{q_0,\infty}(\R^d)}
\;\le\; C(1+L)^{1/q_0}\, 2^{j\left(\frac{d+1}{2}\left(\frac{1}{2}-\frac{1}{q_0}\right)-\frac{d-1}{2}\right)} \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q_0} \|f\|_{L^2(\R^d)}.
\end{equation}
\end{proposition}

\begin{proof}
By~\cite[Lemma~2.1]{Le2026LA} and density we may assume $E$ is compact and $f \in \mathcal{S}(\R^d)$.

We first perform the FTC-before-Fourier reduction on $\delta_L$-grids. Set $\delta_L := 2^{-j}/\lceil 1 + L\rceil$ and $F_{j,L}^{(u)} := F_{(\delta_L)}^{(u)}$ for $u \in [0,\tilde{\delta}_L]$. Applying the fundamental theorem of calculus on each interval $I_{k,\delta_L}$ to $s \mapsto A_s^{\Sigma,j} f(x + \gamma(s))$ and invoking~\eqref{eq:dt-identity} express the supremum over $s \in E$ in terms of the discrete grid values on $F_{j,L}^{(0)}$ and an integral over $u \in [0,\tilde{\delta}_L]$ of operators with positive surface measures $\sigma' \in \{\sigma_\Sigma,\, (\omega_a + 2 M_\Sigma)\sigma_\Sigma\}$ acting on $f$ and on $R_{j,a} f$, where $\widehat{R_{j,a} g}(\xi) := i(2^{-j}\xi_a)\widetilde{\chi}(2^{-j}\xi)\widehat{g}(\xi)$ obeys $\|R_{j,a}\|_{L^p \to L^p} \lesssim 1$ for all $1 \le p \le \infty$.

To decouple $s$ in the stationary-phase amplitude $b_\pm^{\sigma'}(2^j s \zeta)$ of~\cite[Lemma~3.1]{Le2026LA}, fix $\psi_0 \in C_c^\infty((\frac{1}{2}, 4))$ equal to $1$ on $[1,2]$ (so $|2^j s \zeta| \ge \frac{1}{2}$ on $\supp\psi_0 \times \supp\chi$) and expand $s \mapsto \psi_0(s)\chi(\zeta) 2^{j\frac{d-1}{2}} b_\pm^{\sigma'}(2^j s \zeta)$ in a $6$-periodic Fourier series on $(0, 6)$.

Integrating by parts three times in $s$ yields Fourier coefficients $a_{j,\pm,n}^{\sigma'}(\zeta)$ ($n \in \Z$) obeying $|\partial_\zeta^\mu a_{j,\pm,n}^{\sigma'}(\zeta)| \lesssim_{\Sigma,\mu} (1+|n|)^{-3}$ for every multi-index $\mu$; the associated multipliers $A_{j,\pm,n}^{\sigma'}$ therefore satisfy $\|A_{j,\pm,n}^{\sigma'}\|_{L^p \to L^p} \lesssim (1+|n|)^{-3}$ for all $1 \le p \le \infty$.

Pick $\varphi_1 \in C_c^\infty(\{\frac{1}{4} \le |\xi| \le 4\})$ equal to $1$ on $\supp\chi$, and set $g_{n,\sigma'} := A_{j,\pm,n}^{\sigma'} f$ and $U_\pm^{\gamma,j} g(x,s) := (e^{\pm i s h_\pm^\Sigma(D)}\varphi_1(2^{-j}D) g)(x + \gamma(s))$. By~\eqref{eq:dt-identity} and the chain rule for $x + \gamma(s)$, both the $s$-derivative and the $\gamma$-velocity produce the multipliers $R_{j,a}$ ($1 \le a \le d$), giving
\begin{equation}\label{eq:ftc-fourier}
\begin{aligned}
M_E^{\Sigma,\gamma,j} f(x)
&\lesssim 2^{-j\frac{d-1}{2}} \sum_{\pm,n,\sigma'} \bigg(\sup_{s' \in F_{j,L}^{(0)}} |U_\pm^{\gamma,j} g_{n,\sigma'}(x,s')| \\
&\qquad + 2^j (1 + L) \int_0^{\tilde{\delta}_L} \sum_{a=1}^d \sup_{s' \in F_{j,L}^{(u)}} |U_\pm^{\gamma,j} R_{j,a} g_{n,\sigma'}(x,s')|\,du\bigg).
\end{aligned}
\end{equation}
Because $2^j \tilde{\delta}_L d(1 + L) \lesssim_d 1$, applying Minkowski's inequality to~\eqref{eq:ftc-fourier} in $L^{q_0}(\R^d)$ and in the Banach weak norm $\|\cdot\|_{L^{q_0,\infty}}^*$ ($q_0 > 1$) incurs no external $L$-factor. Passing to the product space $X_u := (\R^d \times F_{j,L}^{(u)}, dx \times \#)$ via
\[
\Big\|\sup_{s' \in F_{j,L}^{(u)}} |H(\cdot,s')|\Big\|_{L^{q_0,\infty}(\R^d)} \;\le\; \|H\|_{L^{q_0,\infty}(X_u)}
\]
reduces~\eqref{eq:ttstar-strong}--\eqref{eq:ttstar-weak} to estimating $U_\pm^{\gamma,j}$ uniformly in $u \in [0,\tilde{\delta}_L]$.

We now prove the scalar-$L^{q_0}(X_u)$ $TT^*$ estimate for $U_\pm^{\gamma,j}$ on $X = X_u$ ($F := F_{j,L}^{(u)}$). Partition $F \times F$ into $\mathcal{Z}_{0,j}(s) := \{s' \in F : |s - s'| < 2^{-j}\}$ and $\mathcal{Z}_{n,j}(s) := \{s' \in F : 2^{n-j-1} \le |s - s'| < 2^{n-j}\}$ for $1 \le n \le j + 1$, and let $S_{n,j}$ be the corresponding summand of $U_\pm^{\gamma,j}(U_\pm^{\gamma,j})^*$. Its kernel has the form
\[
K_{n,j}(x,s; x',s') = 2^{jd} \int_{\R^d} e^{i\langle 2^j(x - x' + \gamma(s) - \gamma(s')),\, \xi\rangle \pm i 2^j(s - s')h_\pm^\Sigma(\xi)} |\varphi_1(\xi)|^2\,d\xi.
\]
By~\eqref{eq:phase-convex}, the support function $h_\pm^\Sigma$ is smooth, $1$-homogeneous, and uniformly strictly convex on $\xi^\perp$ with $h_\pm^\Sigma(\xi) \ge r_{\min}|\xi|$ and $\nabla_\xi^2 h_\pm^\Sigma(\xi)|_{\xi^\perp} \ge c_1(\Sigma)|\xi|^{-1} I_{d-1}$. Hence the stationary-phase estimate of~\cite[Proposition~3.2]{Le2026LA} gives
\[
\|S_{n,j}\|_{L^1(X) \to L^\infty(X)} \;\lesssim_{\Sigma}\; 2^{jd}\, 2^{-n\frac{d-1}{2}},
\]
completely independently of $L$ and $\gamma$.

On $L^2(X)$, covering $[s - 2^{n-j} - \tilde{\delta}_L, s + 2^{n-j} + \tilde{\delta}_L] \cap [1,2]$ by at most $4$ subintervals of length $\min(1, 2^{n-j})$ shows that each slice contains at most $C(1+L) 2^{(n-j)\alpha_0}\Lambda_{2^{-j}}^{(E)}(\alpha_0)$ points of $F$. By $L^2$-unitarity of $e^{\pm i s h_\pm^\Sigma(D)}$ and Schur's test,
\[
\|S_{n,j}\|_{L^2(X) \to L^2(X)} \;\lesssim\; (1+L)\, 2^{(n-j)\alpha_0} \Lambda_{2^{-j}}^{(E)}(\alpha_0).
\]
Riesz--Thorin interpolation between $L^1(X) \to L^\infty(X)$ and $L^2(X) \to L^2(X)$ produces $\|S_{n,j}\|_{L^{q_0'}(X) \to L^{q_0}(X)}$ with exact $n$-exponent zero, yielding~\eqref{eq:ttstar-strong} upon summing $0 \le n \le j + 1$. When $q_0 > 2$, splitting $n \le n_*$ ($L^2$) against $n > n_*$ ($L^1 \to L^\infty$) verbatim as in~\cite[Proposition~3.2]{Le2026LA} removes the $j^{1/2}$ factor and proves~\eqref{eq:ttstar-weak}.
\end{proof}

Next we transfer the curved planar conic bilinear restriction engine of~\cite[Proposition~3.4]{Le2026LA} (which invokes the sharp bilinear conic restriction theorem of Candy~\cite{Candy2019} and Jungjin Lee~\cite{LeeJ2011}, removing the scale-$\varepsilon$ loss of Sanghyuk Lee~\cite{LeeS2006}) to arbitrary $L$-Lipschitz shifts $\gamma : [1,2] \to \R^2$. Because Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} removes the shift $\gamma$ via spatial translation invariance $y = x + \gamma(a_k + s)$ while routing the spatial velocity $\gamma'$ into a single factor $(1+L)^{1/q}$, the unshifted discrete spacetime estimates of~\cite[Proposition~3.4]{Le2026LA} lift directly with exact $(1+L)^{1/q}$ scaling.

\begin{proposition}[Unified planar $L$-Lipschitz conic bilinear restriction]\label{prop:bilinear-2d}
Let $d = 2$, $\Sigma \subset \R^2$ be admissible with $0 \in \Omega_\Sigma$, $E \subset [1,2]$ be nonempty, and $\gamma : [1,2] \to \R^2$ be $L$-Lipschitz \textup{(}$0 \le L < \infty$\textup{)}.
\begin{enumerate}
\item For every $\alpha_0 \in (\frac{1}{3}, 1]$, every $q \in (\frac{8}{3} + 2\alpha_0, \infty)$ with $\frac{1}{p} = 1 - \frac{1 + 2\alpha_0}{q}$, and every $j \ge 1$,
\begin{equation}\label{eq:2d-bilinear}
\|M_E^{\Sigma,\gamma,j} f\|_{L^q(\R^2)}
\;\lesssim_{\Sigma,\alpha_0,q}\; (1+L)^{1/q} \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q}\, 2^{j\left(1 - \frac{3 + 3\alpha_0}{q}\right)} \|f\|_{L^p(\R^2)}.
\end{equation}
\item For every $(u_0,v_0) \in \partial_{\mathrm{II}} S(E)$ \textup{(}with $\alpha_0 = \alpha(u_0,v_0)$ and $\nu_0 = \nu_E^\sharp(\alpha_0) = \nu_{\mathrm{crit}}(u_0,v_0)$\textup{)},
\[
\Big\|\sup_{s \in E} |A_s^\Sigma f(\cdot + \gamma(s))|\Big\|_{L^{p_0,1}(\R^2) \to L^{q_0,\infty}(\R^2)}
\;\lesssim_{\Sigma,u_0,v_0}\; (1+L)^{v_0} \mathcal{L}_E(\alpha_0,\nu_0)^{v_0}.
\]
\item For every $j \ge 1$,
\begin{equation}\label{eq:2d-L5}
\begin{aligned}
\|A_s^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])}
&+ 2^{-j}\|\partial_s A_s^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])} \\
&+ 2^{-j}\|\nabla_x A_s^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])}
\;\lesssim_{\Sigma}\; 2^{-\frac{1}{4} j} \|f\|_{L^5(\R^2)}, \\
\|M_{[1,2]}^{\Sigma,\gamma,j} f\|_{L^5(\R^2)}
&\;\lesssim_{\Sigma}\; (1+L)^{1/5}\, 2^{-\frac{1}{20} j} \|f\|_{L^5(\R^2)}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For part~\textup{(a)}, recall from the proof of~\cite[Proposition~3.4]{Le2026LA} that the unshifted ($\gamma \equiv 0$) discrete spacetime bound
\[
\|A_\tau^{\Sigma,j} f\|_{L^q(\R^2 \times F_{(2^{-j})}^{(s)})}
\;\lesssim_{\Sigma,\alpha_0,q}\; \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q}\, 2^{j\left(1 - \frac{3 + 3\alpha_0}{q}\right)} \|f\|_{L^p(\R^2)}
\]
holds uniformly in $s \in [0, 2^{-j}]$, and likewise for every smooth positive surface measure $\sigma' \in \{(\omega_a + 2 M_\Sigma)\sigma_\Sigma\}$ on $\Sigma$.

Using the $L^p$-bounded multipliers $\widehat{R_{j,a} g}(\xi) = i(2^{-j}\xi_a)\widetilde{\chi}(2^{-j}\xi)\widehat{g}(\xi)$ from Proposition~\ref{prop:ttstar}, we have $2^{-j}\partial_{x_a} A_\tau^{\Sigma,j} f = A_\tau^{\Sigma,j}(R_{j,a} f)$, while~\eqref{eq:dt-identity} expresses $2^{-j}\partial_\tau A_\tau^{\Sigma,j} f$ as a finite linear combination of $A_\tau^{\sigma',j}(R_{j,a} f)$. Hence both derivatives $2^{-j}\partial_\tau A_\tau^{\Sigma,j} f$ and $2^{-j}\nabla_x A_\tau^{\Sigma,j} f$ satisfy the same $L^q(\R^2 \times F_{(2^{-j})}^{(s)})$ bound. Substituting these estimates into Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} at $h = 2^{-j}$ (where $\tilde{h} = 2^{-j}$ cancels $2^j$ and spatial translation invariance $y = x + \gamma(a_k + s)$ eliminates $\gamma$) proves~\eqref{eq:2d-bilinear} with the exact factor $(1+L)^{1/q}$.

For part~\textup{(b)}, applying the Bourgain $J$-split~\cite[Lemma~3.3(b)]{Le2026LA} between Lemma~\ref{lem:q-ftc}\textup{(b)} at $(1,0)$ and~\eqref{eq:2d-bilinear} at any $q_1 \in (\frac{8}{3} + 2\alpha_0, q_0)$ with $\frac{1}{p_1} = 1 - \frac{1 + 2\alpha_0}{q_1}$ (giving interpolation weight $\tau = v_0 q_1$, so $((1+L)^{1/q_1}\mathcal{L}_E(\alpha_0,\nu_0)^{1/q_1})^\tau = (1+L)^{v_0}\mathcal{L}_E(\alpha_0,\nu_0)^{v_0}$), together with Lemma~\ref{lem:q-ftc}\textup{(a)} for $j = 0$, yields the stated restricted weak-type estimate.

For part~\textup{(c)}, the first two terms of~\eqref{eq:2d-L5} are~\cite[Proposition~3.4(c)]{Le2026LA}, while the third term $2^{-j}\|\nabla_x A_s^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])}$ follows via $2^{-j}\partial_{x_a} A_s^{\Sigma,j} f = A_s^{\Sigma,j}(R_{j,a} f)$ and the $L^5$-boundedness of $R_{j,a}$. Combining the first estimate of~\eqref{eq:2d-L5} with the single-radius bound $\|A_1^{\Sigma,j}\|_{L^5 \to L^5} \lesssim_\Sigma 2^{-\frac{1}{5} j}$ (by Riesz--Thorin between $L^2 \to L^2$ with norm $\lesssim 2^{-\frac{1}{2} j}$ and $L^\infty \to L^\infty$ with norm $\lesssim 1$) inside Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} at $q = 5$, $h = 1$, and $E = [1,2]$ gives the second estimate of~\eqref{eq:2d-L5}.
\end{proof}

\begin{proposition}[$R$-uniform sufficiency for $d \ge 3$ and $d = 2$, $u \ge \frac{1}{2}$, and sharp $(1+L)^{v_0}$ endpoints]\label{prop:single-scale}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible with $0 \in \Omega_\Sigma$, $\mathcal{E} \subset (0,\infty)$ be nonempty \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)}, and $\Gamma : \mathcal{E} \to \R^d$ be non-tangential $L$-Lipschitz. Then $S(\mathcal{E}) \cap \{u \ge \frac{1}{2}\} \subset \overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}}$ and $[Q_1, Q_{2,\beta}) \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}$ in every $d \ge 2$, $S(\mathcal{E}) \subset \overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}}$ when $d \ge 3$, and all local endpoint and $(1+L)^{v_0}$ upper-bound assertions of Theorem~\ref{thm:approach}\textup{(b)} hold.
\end{proposition}

\begin{proof}
Replacing~\cite[Lemma~3.1, Proposition~3.2, and Proposition~3.4]{Le2026LA} by Lemma~\ref{lem:q-ftc}, Proposition~\ref{prop:ttstar}, and Proposition~\ref{prop:bilinear-2d} inside the Bourgain $J$-split and off-diagonal Marcinkiewicz proof of~\cite[Proposition~3.5]{Le2026LA} tracks the explicit factor $(1+L)^{v_0}$ verbatim at every step.

On $\partial_{\mathrm{I}} S(E)$, setting $\tau = 2(1 - u_0)$ and $q_1 = \frac{2(1 - u_0)}{v_0} \ge 2$ (so $\frac{\tau}{q_1} = v_0$) and applying the $J$-split between $(1,0)$ and~\eqref{eq:ttstar-weak} when $q_1 > 2$---or the $L^2 \to L^2$ bound of Lemma~\ref{lem:q-ftc}\textup{(b)} in the boundary case $q_1 = 2$, where $u_0 + v_0 = 1$ (namely $Q_{3,\beta}$ for $\beta < d - 1$)---yields norm $\lesssim (1+L)^{v_0}\mathcal{L}_E(\alpha_0,\nu_0)^{v_0}$, while $\partial_{\mathrm{II}} S(E)$ is Proposition~\ref{prop:bilinear-2d}\textup{(b)}.

On $[Q_{2,\beta}, Q_{3,\beta}]$ ($\beta < d - 1$, valid since it uses only Lemma~\ref{lem:q-ftc}), the $J$-split between $(1,0)$, $(1,1)$, and $(\frac{1}{2},\frac{1}{2})$ yields norm $\lesssim (1+L)^{v_0}\mathcal{M}^\beta(E)^{v_0}$, upgraded by off-diagonal Marcinkiewicz to strong type on $(Q_{2,\beta}, Q_{3,\beta})$ when $\beta < 1$ and by Lorentz splitting to $L^{d/(d-1),1} \to L^{q_0,1}$ with norm $\lesssim (1+L)^{v_0}$ on $(Q_{2,1}, Q_{3,1})$ in $d \ge 3$.

In $d = 2$ at $\beta = 1$, interpolating $\|M_{[1,2]}^{\Sigma,\gamma,j}\|_{L^2 \to L^2} \lesssim (1+L)^{1/2}$ with~\eqref{eq:2d-L5} and $(0,0)$ closes $[Q_1, Q_{2,1})$ and $(\frac{1}{2},\frac{1}{2})$. Along the $\alpha_0 = 1$ line $u = 1 - 3v$ of~\eqref{eq:2d-bilinear}, the anchors $A_{\mathrm{L}} = (\frac{23}{59}, \frac{12}{59})$ ($q = \frac{59}{12} \in (\frac{14}{3}, 5)$, negative $2^j$-exponent $-\frac{1}{59}$) and $B_{\mathrm{L}} = (\frac{1}{2}, \frac{1}{6})$ ($q = 6$, positive $2^j$-exponent $+\frac{1}{6}$) straddle $Q_{4,1} = (\frac{2}{5}, \frac{1}{5})$ with opposite signs, so interpolating them with $P = Q_{2,1} = (\frac{1}{2},\frac{1}{2})$ yields strong type with norm $\lesssim (1+L)^{v_0}$ on the open boundary segment $(Q_{2,1}, Q_{4,1})$.

Finally, for $d \ge 3$, $u(Q_{4,1}) > \frac{1}{2}$ places $\{\frac{1}{2}\} \times [\frac{1}{2d}, \frac{1}{2}] \subset S(\mathcal{E})$, so radial interpolation from $(0,0)$ closes all of $S(\mathcal{E})$.
\end{proof}
\section{Non-Inductive Two-Dimensional Extension for \texorpdfstring{$u < 1/2$}{u < 1/2}}\label{sec:2d-hard}

In dimension $d = 2$, we retain from~\cite[\S4]{Le2026LA} the parameters $(u_0, v_0, q_1, v_1)$ associated with $\alpha_0 \in (0,1]$ and $\nu_0 \in [\alpha_0, 1]$ ($\alpha_0 + \nu_0 > 1$):
\begin{equation}\label{eq:2d-params}
v_0 := \frac{1}{3 + 3\alpha_0 - \nu_0}, \quad
u_0 := \frac{2 + \alpha_0 - \nu_0}{3 + 3\alpha_0 - \nu_0} < \frac{1}{2}, \quad
q_1 := 2(3 - 2\nu_0) \in [2,4), \quad
v_1 := \frac{1}{q_1},
\end{equation}
together with Zahl's localized $C^2$ $r$-ball multiplicity bound~\cite[Proposition~4.3]{Le2026LA} (derived from~\cite[Proposition~4.4]{Zahl2026}). Only one geometric input changes in the presence of an $L$-Lipschitz shift $\gamma : [1,2] \to \R^2$. For the planar $u < \frac{1}{2}$ regime of negative power weights in Section~\ref{sec:proofs}, we also require a scale-$r_\star$ localized version with covering constant $A_0 = \widetilde{A}_0 r_\star^{|\gamma_0|/v_0}$ ($\widetilde{A}_0 \ge 1$): the factor $A_0^{v_0} = \widetilde{A}_0^{v_0} r_\star^{|\gamma_0|}$ must cancel the negative-weight blowup $r_\star^{\gamma_0}$, which fails at low and intermediate frequencies $2^k \le r_\star^{-1}$ unless localizing to $B_{r_\star} \times I_{r_\star}$ caps every cluster radius at $r \lesssim r_\star$.

\begin{proposition}[$L$-Lipschitz and scale-$r_\star$ localized 2D $u < \frac{1}{2}$ closure]\label{prop:2d-extension}
Let $d = 2$, $\Sigma \subset \R^2$ be admissible with $0 \in \Omega_\Sigma$, and $\gamma : [1,2] \to \R^2$ be $L$-Lipschitz. Assume~\eqref{eq:2d-params}, and define the $\delta$-tubular maximal operator
\[
M_E^{\Sigma,\gamma,(\delta)} f(x) := \sup_{t \in E} \frac{1}{\delta} \int_{(x + \gamma(t) + t\Sigma)^\delta} |f(y)|\,dy.
\]
\begin{enumerate}
\item For every $\varepsilon > 0$ there exist $\eta_\varepsilon = \eta_\varepsilon(\Sigma,\varepsilon) > 0$ and $C_\varepsilon = C(\alpha_0,\nu_0,\varepsilon,\Sigma,L) < \infty$ such that for every $\delta \in (0,\frac{1}{2}]$, every $A_0 \ge 1$, every nonempty $E \subset [1,2]$ obeying $\Lambda_{2^{-k}}^{(E)}(\alpha_0) \le A_0\, 2^{k(\nu_0 + \eta_\varepsilon)}$ for all $k \ge 0$, every finite-measure $F \subset \R^2$, and every $\lambda > 0$,
\begin{equation}\label{eq:2d-tubular-ext}
\lambda \cdot \big|\{x \in \R^2 : M_E^{\Sigma,\gamma,(\delta)}\one_F(x) > \lambda\}\big|^{v_0}
\;\le\; C_\varepsilon\, A_0^{v_0}\, \delta^{-\varepsilon}\, |F|^{u_0}.
\end{equation}
\item \emph{Scale-$r_\star$ localization for small $r_\star$-weighted $A_0$.} Suppose in addition that $r_\star \in (0,1]$, $E \subset I_{r_\star}$ for an interval of length $r_\star$, $x$ is restricted to a ball $B_{r_\star}$ of radius $r_\star$, and $A_0 := \widetilde{A}_0 r_\star^{|\gamma_0|/v_0}$ for some $\widetilde{A}_0 \ge 1$ and $\gamma_0 \in [u_0 - 2v_0, 0)$ with $\Lambda_{2^{-k}}^{(E)}(\alpha_0) \le A_0\, 2^{k(\nu_0 + \eta_\varepsilon)}$ for all $2^k > r_\star^{-1}$. Then~\eqref{eq:2d-tubular-ext} holds with $M_E^{\Sigma,\gamma,(\delta)}\one_F$ replaced by $\one_{B_{r_\star}} M_E^{\Sigma,\gamma,(\delta)}\one_F$ and $A_0^{v_0} = \widetilde{A}_0^{v_0} r_\star^{|\gamma_0|}$.
\end{enumerate}
\end{proposition}

\begin{proof}
To prove~\textup{(a)}, we verify the two modifications to~\cite[Lemma~4.2 and Theorem~4.1]{Le2026LA}. First, applying the nonnegative compact-Fourier majorant $K_\delta(w) = (2\delta)^{-2}\check{\Phi}_0(w/(2\delta))$ of~\cite[Lemma~4.2]{Le2026LA} reduces $M_{E \cap I_r}^{\Sigma,\gamma,(\delta)} f$ to $\sum_{2^k < 2\delta^{-1}} M_{E \cap I_r}^{\Sigma,\gamma,k}(|f| * K_\delta)$. Replacing~\cite[Lemma~3.1 and Proposition~3.2]{Le2026LA} by Lemma~\ref{lem:q-ftc} and Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-strong} yields the identical local-$r$ estimate
\begin{equation}\label{eq:local-r-ext}
\big\|M_{E \cap I_r}^{\Sigma,\gamma,(\delta)} f\big\|_{L^{q_1}(B_r)}
\;\le\; C_{\mathrm{A}}(\alpha_0,\nu_0,\eta',\Sigma,L)\, A_0^{v_1}\, \delta^{-\eta'}\, r^{(\alpha_0+\nu_0-1)v_1}\, \|f\|_{L^2(\R^2)}
\end{equation}
for all $r \in (0, 4(1+L)]$.

Second, we verify the cinematic curve-family hypotheses of~\cite[Proposition~4.3]{Le2026LA}. For $M_E^{\Sigma,\gamma,(\delta)}$, the map $\Theta_\gamma(x,t) := (x + \gamma(t), t)$ is $(1+L)$-bi-Lipschitz on $\R^2 \times [1,2]$. Tiling $\R^2 \times [1,2]$ by boxes of side length $\frac{\rho_0(\Sigma)}{4(1+L)}$ keeps the translated centers $\tilde{x} = x + \gamma(t)$ inside a $\frac{1}{4}\rho_0(\Sigma)$-box, leaving the nonvanishing isotropic cinematic Wronskian $\det\frac{\partial(f_{\tilde{x},t}, f'_{\tilde{x},t}, f''_{\tilde{x},t})}{\partial(\tilde{x}_2, \tilde{x}_1, t)} = \frac{(\phi_a'')^2}{t^3} \ge \frac{1}{8}\kappa_{\min}^2 > 0$ unchanged and feeding $\delta'$-separated curves $\mathcal{C} = \{f_{x_i + \gamma(t_i), t_i}\}$ directly into~\cite[Proposition~4.3]{Le2026LA}.

Pairing~\eqref{eq:local-r-ext} with~\cite[Proposition~4.3]{Le2026LA} via the exact $r$-cancellation weight $\phi = \frac{2(\alpha_0+\nu_0-1)}{2\alpha_0+1}$ of~\cite[Theorem~4.1]{Le2026LA} proves~\eqref{eq:2d-tubular-ext}.

For part~\textup{(b)}, because $(x,t) \in B_{r_\star} \times I_{r_\star}$, the curve family $\mathcal{C}$ has $C^2$-diameter at most $C_1(1+L)r_\star$, so every cluster radius in~\cite[Proposition~4.3]{Le2026LA} obeys $r \le C_2(1+L)r_\star$.

Put $\Omega := \{x \in B_{r_\star} : M_E^{\Sigma,\gamma,(\delta)}\one_F(x) > \lambda\}$, and recall from~\cite[Theorem~4.1]{Le2026LA} the uniform $L^\infty$-bound constant $B_\Sigma = B_\Sigma(\Sigma)$ (satisfying $\|M_E^{\Sigma,\gamma,(\delta)}\|_{L^\infty \to L^\infty} \le B_\Sigma$) and the small-scale threshold $\delta_0(\mathcal{F}_{a,b}, \varepsilon_1) > 0$. We first verify the base cases $\delta \ge \delta_0(\mathcal{F}_{a,b}, \varepsilon_1)$ and $|\Omega| \le 100\delta^2$ of~\cite[Theorem~4.1]{Le2026LA}, which previously used $A_0 \ge 1$.

Whenever $\delta \ge r_\star$ (or $|\Omega| \le 100\delta^2$ with $\delta < r_\star$), the trivial bounds $|F| \gtrsim \lambda\delta$, $\lambda \le B_\Sigma$, and $|\Omega| \le |B_{r_\star}| \sim r_\star^2$ (respectively $100\delta^2$) yield
\[
\lambda |\Omega|^{v_0} \;\lesssim\; r_\star^{2v_0 - u_0}|F|^{u_0} \;\le\; r_\star^{|\gamma_0|}|F|^{u_0} \;\le\; \widetilde{A}_0^{v_0} r_\star^{|\gamma_0|}|F|^{u_0} \;=\; A_0^{v_0}|F|^{u_0}
\]
(since $\widetilde{A}_0 \ge 1$ and $\gamma_0 \ge u_0 - 2v_0$), while for $r_\star > \delta_0$ and $\delta \ge \delta_0$ we have $A_0 \ge \mbox{$\delta_0^{|\gamma_0|/v_0} \gtrsim_{\mathcal{F}_{a,b},\varepsilon_1} 1$}$.

It remains to verify that~\eqref{eq:local-r-ext} persists with $A_0 = \widetilde{A}_0 r_\star^{|\gamma_0|/v_0}$ across all three frequency bands of $K_\delta$. Set $r_0 := \min(r, r_\star)$; because $E \subset I_{r_\star}$ already has diameter at most $r_\star$, the set $E \cap I_r$ lies in an interval of length $r_0$ with $r \le C_2(1+L)r_0$. For high frequencies $2^k > r_0^{-1} \ge r_\star^{-1}$, the covering hypothesis $\Lambda_{2^{-k}}^{(E)}(\alpha_0) \le A_0\, 2^{k(\nu_0 + \eta_\varepsilon)}$ enters directly with $A_0^{v_1}$.

For intermediate frequencies $1 \le 2^k \le r_0^{-1}$, note that $2v_0 - u_0 = (\nu_0 - \alpha_0)v_0$ and $\gamma_0 \ge u_0 - 2v_0$ imply $\nu_0 - \alpha_0 \ge |\gamma_0|/v_0$, so the per-block factor obeys (since $\widetilde{A}_0 \ge 1$)
\[
r^{2v_1 - 1/2} = r^{(\alpha_0+\nu_0-1)v_1}\, r^{(\nu_0-\alpha_0)v_1} \;\lesssim\; r^{(\alpha_0+\nu_0-1)v_1}\, r_\star^{(\nu_0-\alpha_0)v_1} \;\le\; r^{(\alpha_0+\nu_0-1)v_1} A_0^{v_1}.
\]
For $k = 0$, $3 - \alpha_0 - \nu_0 = (3 - 2\nu_0) + (\nu_0 - \alpha_0) \ge 1 + |\gamma_0|/v_0$ likewise yields~\eqref{eq:local-r-ext} and hence~\eqref{eq:2d-tubular-ext} with $A_0^{v_0} = \widetilde{A}_0^{v_0} r_\star^{|\gamma_0|}$.
\end{proof}

Combining Proposition~\ref{prop:2d-extension}\textup{(a)}, Proposition~\ref{prop:single-scale}, Lemma~\ref{lem:metric-equiv}, off-diagonal Marcinkiewicz interpolation~\cite[Theorem~1.4.19]{Grafakos2014}, and ray-shooting from $(0,0)$ closes the $R$-uniform type set: $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}} = S(\mathcal{E})$ for every non-tangential $L$-Lipschitz $\Gamma$.
\section{Global Diagonal \texorpdfstring{$L^p$}{Lp} and Fractional Interior Closure}\label{sec:global-frac}

We lift the $R$-uniform local bounds of Sections~\ref{sec:osc}--\ref{sec:2d-hard} to global diagonal $L^p$ and global fractional $L^p \to L^q$ estimates for non-tangential $L$-Lipschitz approach graphs $V_\Gamma$ using standard isotropic Littlewood--Paley projections.

\begin{proposition}[Global diagonal $L^p$ and fractional interior closure]\label{prop:global-frac}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible \textup{(}$0 \in \overline{\Omega_\Sigma}$ not required\textup{)}, $\mathcal{E} \subset (0,\infty)$ be nonempty \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)}, and $\Gamma : \mathcal{E} \to \R^d$ be non-tangential $L$-Lipschitz. Set $\widehat{Q_{k,0} f}(\xi) := \chi_0(2^k|\xi|)\widehat{f}(\xi)$ and $\widehat{Q_{k,\ell} f}(\xi) := \chi(2^{k-\ell}|\xi|)\widehat{f}(\xi)$ \textup{(}$\ell \ge 1$\textup{)}, together with the dyadic pieces
\[
M_{k,\nu}^{(\ell)} f(x) := \sup_{s \in \mathcal{E} \cap [2^k,2^{k+1}]} s^\nu \big|A_s^\Sigma(Q_{k,\ell} f)(x + \Gamma(s))\big|, \qquad
\mathcal{M}_\nu^{(\ell)} f(x) := \sup_{k \in \Z} M_{k,\nu}^{(\ell)} f(x).
\]
Then:
\begin{enumerate}
\item For every $p \in (1 + \frac{\beta}{d-1}, \infty]$, $\|\mathcal{M}_{V_\Gamma}^{*,\Sigma}\|_{L^p \to L^p} < \infty$. Moreover, whenever $\beta < d - 1$ and $w = \frac{1}{p} \in [\frac{1}{2}, \frac{d-1}{d-1+\beta})$,
\begin{equation}\label{eq:diag-decay}
\|\mathcal{M}_0^{(\ell)}\|_{L^p(\R^d) \to L^p(\R^d)} \;\lesssim_{\eta,p}\; (1+\ell)\, 2^{\ell(E_3(w,w) + \eta)} \qquad (\eta > 0,\; \ell \ge 1).
\end{equation}
\item $\Int(S(\mathcal{E})) \cup [Q_1, Q_{2,\beta}) \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By the origin shift of Section~\ref{sec:osc}, assume $0 \in \Omega_\Sigma$. The Littlewood--Paley square-function inequality
\begin{equation}\label{eq:lp-sq}
\Big\|\Big(\sum_{k \in \Z} |Q_{k,\ell} f|^2\Big)^{1/2}\Big\|_{L^p(\R^d)}
\;\lesssim_{p,d,\chi}\; \|f\|_{L^p(\R^d)} \qquad (1 < p < \infty)
\end{equation}
holds uniformly in $\ell \ge 1$ by dilation invariance and the Marcinkiewicz multiplier theorem~\cite[Ch.~IV, \S6, Theorem~$6'$]{Stein1970}.

For~\textup{(a)}, assume $p < \infty$ and decompose $\mathcal{M}_{V_\Gamma}^{*,\Sigma} \le \mathcal{M}_0^{(0)} + \sum_{\ell=1}^\infty \mathcal{M}_0^{(\ell)}$. The $\ell = 0$ piece is dominated pointwise by the Hardy--Littlewood maximal operator $C\mathfrak{M} f$, which is bounded on $L^p$ for all $p > 1$. For $\ell \ge 1$, put $N_\ell := \sup_{k \in \Z} 3 N(\mathcal{E}_{2^k}, 2^{-\ell}) \lesssim_\eta 2^{\ell(\beta + \eta)}$ (Lemma~\ref{lem:metric-equiv}). Combining $\sup_k \le (\sum_k |\cdot|^2)^{1/2}$, $2^k$-scaling, Lemma~\ref{lem:q-ftc}\textup{(b)}, and~\eqref{eq:lp-sq} gives
\[
\|\mathcal{M}_0^{(\ell)}\|_{L^2 \to L^2} \;\lesssim\; 2^{-\ell\frac{d-1}{2}} N_\ell^{1/2} \;\lesssim_\eta\; 2^{\ell\frac{\beta + \eta - (d-1)}{2}},
\]
proving~\eqref{eq:diag-decay} at $w = \frac{1}{2}$. When $d = 2$ and $\beta = 1$, Proposition~\ref{prop:bilinear-2d}\textup{(c)}~\eqref{eq:2d-L5} combined with $\ell^2 \hookrightarrow \ell^5$ and~\eqref{eq:lp-sq} at $p = 5$ gives $\|\mathcal{M}_0^{(\ell)}\|_{L^5 \to L^5} \lesssim 2^{-\ell/20}$; interpolating with $L^2 \to L^2$ (norm $O(1)$) and $L^\infty \to L^\infty$ closes all $p \in (2,\infty)$.

When $\beta < d - 1$, perform a Calder\'on--Zygmund decomposition~\cite[Ch.~I, \S4, Theorem~2]{Stein1993} of $f \in L^1(\R^d)$ at height $\lambda_0 := \frac{\lambda}{N_\ell(1+\ell)}$, writing $f = g + \sum_i b_i$ with $\|g\|_{L^\infty} \lesssim \lambda_0$, $\supp b_i \subset B_i = B(c_i, 2^{m_i})$, $\int b_i = 0$, and $\sum_i |B_i| \lesssim \lambda_0^{-1}\|f\|_{L^1}$. The good part obeys $|\{\mathcal{M}_0^{(\ell)} g > \lambda/2\}| \lesssim \lambda^{-2} 2^{-\ell(d-1)} N_\ell \lambda_0 \|f\|_{L^1} \lesssim \lambda^{-1}\|f\|_{L^1}$.

For each bad piece $b_i$ outside $B_i^* = B(c_i, C_{\mathrm{CZ}} 2^{m_i})$, apply Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} at $q = 1$, $h = 2^{-\ell}$ on each dyadic scale $k \in \Z$. Small scales $k \le m_i - C_0$ contribute $\lesssim N_\ell\|b_i\|_{L^1}$ by Schwartz tails; large scales $k > m_i + \ell$ extract $2^{\ell - (k - m_i)}$ from $\int b_i = 0$ and the mean value theorem, summing to $\lesssim N_\ell\|b_i\|_{L^1}$; and the $\ell + O(1)$ intermediate scales each contribute $\lesssim N_\ell\|b_i\|_{L^1}$ by Lemma~\ref{lem:q-ftc}\textup{(b)}. Summing over $i$ yields $\|\mathcal{M}_0^{(\ell)}\|_{L^1 \to L^{1,\infty}} \lesssim N_\ell(1+\ell)$, and Marcinkiewicz interpolation with $L^2 \to L^2$ establishes~\eqref{eq:diag-decay}.

For~\textup{(b)}, the diagonal $[Q_1, Q_{2,\beta})$ is part~\textup{(a)}. Fix $(u,v) \in \Int(S(\mathcal{E}))$ with $v < u$ (so $1 < p < q < \infty$) and set $\nu := d(u - v) > 0$. Decompose $\mathcal{M}_{V_\Gamma,\nu}^{*,\Sigma} \le \mathcal{M}_\nu^{(0)} + \sum_{\ell=1}^\infty \mathcal{M}_\nu^{(\ell)}$. The $\ell = 0$ piece is dominated pointwise by the fractional maximal operator $C\mathfrak{M}_\nu f(x) = C \sup_{r > 0} r^{\nu - d}\int_{B(0,r)} |f(x-y)|\,dy$, which maps $L^p \to L^q$ for $1 < p < q < \infty$. It remains to show $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim 2^{-c\ell}$ ($c > 0$).

First, suppose $0 < v < u \le \frac{1}{2}$ ($2 \le p < q < \infty$), and abbreviate $M_{\mathcal{E}_{2^k}}^{(\ell)} := M_{\mathcal{E}_{2^k}}^{\Sigma,\Gamma_{2^k},\ell}$. Because $(u,v) \in \Int(S(\mathcal{E})) \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}$, there exist $(u_1,v_1) \in \Int(S(\mathcal{E}))$, a diagonal point $(u_*,u_*) \in (Q_1, Q_{2,\beta})$ with uniform single-scale decay $\sup_k \|M_{\mathcal{E}_{2^k}}^{(\ell)}\|_{L^{p_*} \to L^{p_*}} \lesssim 2^{-c_*\ell}$ ($u_* = \frac{1}{5}$ in $d = 2$ by~\eqref{eq:2d-L5}, or $u_* = \frac{1}{2}$ in $d \ge 3$ by Lemma~\ref{lem:q-ftc}\textup{(b)}), and $\theta \in (0,1)$ with $(u,v) = (1-\theta)(u_1,v_1) + \theta(u_*,u_*)$.

Interpolating between $(u_1,v_1)$ and $(u_*,u_*)$ gives $\sup_k \|M_{\mathcal{E}_{2^k}}^{(\ell)}\|_{L^p \to L^q} \lesssim 2^{-c\ell}$ ($c = \theta c_* > 0$). Applying $\ell^2 \hookrightarrow \ell^p \hookrightarrow \ell^q$, $2^k$-scaling, and~\eqref{eq:lp-sq} then yields
\begin{align*}
\|\mathcal{M}_\nu^{(\ell)} f\|_{L^q}
&\le \Big(\sum_{k \in \Z} \|M_{k,\nu}^{(\ell)} f\|_{L^q}^q\Big)^{1/q}
\lesssim 2^{-c\ell} \Big(\sum_{k \in \Z} \|Q_{k,\ell} f\|_{L^p}^p\Big)^{1/p} \\
&\le 2^{-c\ell} \Big\|\Big(\sum_{k \in \Z} |Q_{k,\ell} f|^2\Big)^{1/2}\Big\|_{L^p}
\lesssim 2^{-c\ell} \|f\|_{L^p}.
\end{align*}

For $u > \frac{1}{2}$ ($p < 2$), the reverse embedding $\ell^p \hookrightarrow \ell^2$ replaces $\ell^2 \hookrightarrow \ell^p$ and blocks this direct Littlewood--Paley lift. Instead, shooting the ray $P(t) = (1,0) + t(u - 1, v)$ ($t \ge 1$) from $(1,0)$ keeps the slope $\alpha(P(t)) \equiv \alpha(u,v)$ constant and varies the fractional order $d(u - v)$ affinely along the ray, allowing Stein analytic interpolation between $(1,0)$ and the point where the ray hits either $u = \frac{1}{2}$ (when $u + v < 1$) or the diagonal $u = v$ (when $u + v \ge 1$).

Fix a countable dense subset $\widetilde{\mathcal{E}} \subset \mathcal{E}$. For any finite subset $\mathcal{F} \subset \widetilde{\mathcal{E}}$, linearize $\mathcal{M}_\nu^{(\ell)}$ via measurable functions $\epsilon : \R^d \to \{\pm 1\}$ and $s : \R^d \to \mathcal{F}$, and set $k(x) := \lfloor \log_2 s(x)\rfloor$.

Second, suppose $u > \frac{1}{2}$ and $u + v < 1$. Along the ray $P(t)$, we have $\Psi_{\mathcal{E}}(P(t)) = 1 + t(\Psi_{\mathcal{E}}(u,v) - 1)$. At $t_1 := \frac{1}{2(1-u)} > 1$, the point $P(t_1) = (\frac{1}{2}, v_1)$ with $v_1 := \frac{v}{2(1-u)} < \frac{1}{2}$ obeys $\Psi_{\mathcal{E}}(\frac{1}{2}, v_1) < 0$. By Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-strong} ($q_1 = 1/v_1 > 2$), $\ell^2 \hookrightarrow \ell^{q_1}$, and Plancherel's theorem, $\|\mathcal{M}_{d(\frac{1}{2}-v_1)}^{(\ell)}\|_{L^2 \to L^{q_1}} \lesssim_\eta \ell^{1/2} 2^{\ell(\Psi_{\mathcal{E}}(\frac{1}{2},v_1) + \eta v_1)}$, while Lemma~\ref{lem:q-ftc}\textup{(b)} gives $\|\mathcal{M}_d^{(\ell)}\|_{L^1 \to L^\infty} \lesssim 2^\ell$.

Applying Stein's analytic interpolation theorem~\cite[Theorem~1.3.7]{Grafakos2014} to
\[
T_z^{(\ell)} f(x) := \epsilon(x)\, s(x)^{d((1-z)+z(\frac{1}{2}-v_1))}\, A_{s(x)}^\Sigma(Q_{k(x),\ell} f)(x + \Gamma(s(x)))
\]
at $z = \theta := 2(1-u) \in (0,1)$, and taking the supremum over finite subsets $\mathcal{F} \uparrow \widetilde{\mathcal{E}}$, yield $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim_\eta \ell^{\theta/2} 2^{\ell(\Psi_{\mathcal{E}}(u,v) + \eta v)}$.

Third, suppose $u > v$ and $u + v \ge 1$ (forcing $u > \frac{1}{2}$ and $\beta < d - 1$). At $t_2 := \frac{1}{1 - u + v} > 1$, the ray hits the diagonal at $P(t_2) = (w,w)$ with $w := \frac{v}{1 - u + v} \in [\frac{1}{2}, 1)$ and $E_3(w,w) = 1 + t_2(E_3(u,v) - 1) < 0$. Interpolating $(1,0)$ (norm $\lesssim 2^\ell$) with $(w,w)$ (norm~\eqref{eq:diag-decay}) via Stein's analytic interpolation at $z = \theta := 1 - u + v \in (0,1)$ gives $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim_\eta (1+\ell)^\theta 2^{\ell(E_3(u,v) + \theta\eta)}$, summing geometrically over $\ell \ge 1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:approach}}\label{sec:proofs}

We prove parts~\textup{(a)}--\textup{(d)} of Theorem~\ref{thm:approach} in turn.

\begin{proof}[Proof of Theorem~\ref{thm:approach}\textup{(a)}]
Assume $0 \in \Omega_\Sigma$ (by the origin shift of Section~\ref{sec:osc}) and suppose $C := \sup_{F \subset E \text{ finite}} \|\mathcal{M}_{V_{\gamma|_F}}^{*,\Sigma}\|_{L^{p,1} \to L^{q,\infty}} < \infty$ at $(u,v) \ne (0,0)$. Fix $t_0 \in E$. Testing $f_\delta := \one_{(t_0\Sigma)^{2\delta}}$ (which satisfies $A_{t_0}^\Sigma f_\delta(\cdot + \gamma(t_0)) = 1$ on $B(-\gamma(t_0), \delta)$ and $|(t_0\Sigma)^{2\delta}| \sim_\Sigma \delta$) yields $\delta^{dv} \lesssim_\Sigma C\,\delta^u$ as $\delta \to 0^+$, forcing $u \le d v$ (and in particular $v > 0$, since $(u,v) \ne (0,0)$). Likewise, testing $f_R := \one_{B(0, R + 2r_{\max})}$ (which satisfies $A_{t_0}^\Sigma f_R(\cdot + \gamma(t_0)) = 1$ on $B(-\gamma(t_0), R)$) yields $R^{dv} \lesssim C\,R^{du}$ as $R \to \infty$, forcing $u \ge v$.

Because an arbitrary shift $\gamma$ destroys the centered nesting of the shells $t\Sigma$, the standard disjoint-shell lower bound fails and must be replaced by an almost-disjointness union bound for arbitrary shifts of distinct radii: for any $C_0\rho$-separated finite set $\widetilde{F}' \subset [\frac{1}{2}, 1]$ ($\#\widetilde{F}' = M$, $\rho \in (0, c_0)$), arbitrary centers $\{c_{\tilde{t}}\}_{\tilde{t} \in \widetilde{F}'} \subset \R^d$, shells $\widetilde{S}_{\tilde{t}} := c_{\tilde{t}} \mp \tilde{t}\Sigma$, and measurable subsets $S_{\tilde{t}}^* \subset \widetilde{S}_{\tilde{t}}^{c_3\rho}$ satisfying $|S_{\tilde{t}}^*| \ge \frac{1}{2}|\widetilde{S}_{\tilde{t}}^{c_3\rho}| \gtrsim_\Sigma \rho$, we claim that
\begin{equation}\label{eq:arb-shift-union}
\Big|\bigcup_{\tilde{t} \in \widetilde{F}'} S_{\tilde{t}}^*\Big| \;\gtrsim_{\Sigma,\varepsilon}\; \rho^{2\varepsilon} M\rho \qquad (\forall \varepsilon > 0).
\end{equation}
When $d \ge 3$, let $\mu_{\tilde{t}}^\rho$ be the $\rho$-mollification of $\sigma_{\widetilde{S}_{\tilde{t}}}$. On the Fourier side, assuming by symmetry that $\tilde{t}_1 > \tilde{t}_2$, both the difference phase $\tilde{t}_1 h_+^\Sigma(\xi) - \tilde{t}_2 h_+^\Sigma(\xi) = (\tilde{t}_1 - \tilde{t}_2)h_+^\Sigma(\xi)$ and the cross phase $\tilde{t}_1 h_+^\Sigma(\xi) + \tilde{t}_2 h_-^\Sigma(\xi)$ have strictly positive tangential Hessian, so stationary phase yields
\[
\langle \mu_{\tilde{t}_1}^\rho, \mu_{\tilde{t}_2}^\rho\rangle \;\lesssim_\Sigma\; |\tilde{t}_1 - \tilde{t}_2|^{-1}\log(2/\rho)
\]
independently of $c_{\tilde{t}_1} - c_{\tilde{t}_2}$ (with the $\log(2/\rho)$ factor absent when $d \ge 4$). Summing over $\widetilde{F}'$ and applying Cauchy--Schwarz prove~\eqref{eq:arb-shift-union} with $\log(2/\rho)^{-2}$ in place of $\rho^{2\varepsilon}$ (and $\log(2/\rho)^{-1}$ when $d \ge 4$).

When $d = 2$, tiling $\R^2$ into $\frac{1}{4}\rho_0(\Sigma)$-squares and applying~\cite[Proposition~4.3]{Le2026LA} to the graph arcs of $\widetilde{S}_{\tilde{t}}$ (where any $C^2$ $r$-ball contains at most $M_B \lesssim r/\rho$ distinct radii from the $C_0\rho$-separated set $\widetilde{F}'$) give $\|\sum_{\tilde{t}} \one_{S_{\tilde{t}}^*}\|_{L^{3/2}}^{3/2} \lesssim_{\Sigma,\varepsilon} \rho^{-\varepsilon}\rho M$, and H\"older's inequality yields~\eqref{eq:arb-shift-union}.

Testing $f = \one_{B(0, 2\delta)}$ on the union of $\delta$-neighborhoods of $-\gamma(t) - t\Sigma$ via~\eqref{eq:arb-shift-union} gives $E_3(u,v) \le 0$.

To prove $\Psi_E(u,v) \le 0$, we cannot simply test a single fixed normal direction $u_* \in \Sph^{d-1}$ as in the centered Knapp argument: an adversarial shift $\gamma$ can collapse all dual slabs at a fixed $u_*$ onto a single point (for example, $\gamma(t) = -t\omega(u_*)$). Instead, tiling the full shell across all directions lets the full-shell union bound~\eqref{eq:arb-shift-union} defeat arbitrary shifts before we pigeonhole a non-collapsing direction $u_*$. Accordingly, fix any subinterval $J \subset [1,2]$ with $\delta \le |J| \le 1$, fix $a_0 \in J$, put $\rho := \delta/|J|$, take a maximal $C_0\delta$-separated subset $F \subset E \cap J$, and cover $\Sph^{d-1}$ by a $c_4(\delta/\sqrt{\rho})$-net $\mathcal{U}$ of cardinality $\sim \delta^{-(d-1)}\rho^{(d-1)/2}$.

For each direction $u_* \in \mathcal{U}$, let $\omega(u_*) \in \Sigma$ be the unique point with outward unit normal $u_*$. Let $U(u_*)$ be the curved cap centered at $0$ along $a_0(\Sigma - \omega(u_*))$ of thickness $2\delta$ and tangential radius $c\sqrt{\rho}$ (so $|U(u_*)| \sim \delta\rho^{(d-1)/2}$), and let $\Omega_t^\gamma(u_*)$ be the shifted dual cap-slab centered at $-\gamma(t) - t\omega(u_*)$ of thickness $c_3\delta$ and tangential radius $c_4\delta/\sqrt{\rho}$. Because $|t - a_0|\rho \le |J|\rho = \delta$, we have the pointwise lower bound $A_t^\Sigma \one_{U(u_*)}(\cdot + \gamma(t)) \gtrsim \rho^{(d-1)/2}$ on $\Omega_t^\gamma(u_*)$.

Because the spacing of $\mathcal{U}$ matches the tangential radius $c_4\delta/\sqrt{\rho}$ (with $t \in [1,2]$), the union $\bigcup_{u_* \in \mathcal{U}} \Omega_t^\gamma(u_*)$ covers a fixed positive fraction of $(-\gamma(t) - t\Sigma)^{c_3\delta}$ (measure $\sim_\Sigma \delta$). Rescaling by $1/2$ maps $F$ into a $C_0(\delta/2)$-separated subset of $[\frac{1}{2}, 1]$, so applying~\eqref{eq:arb-shift-union} at scale $\delta/2$ gives $|\bigcup_{t \in F} \bigcup_{u_* \in \mathcal{U}} \Omega_t^\gamma(u_*)| \gtrsim_{\Sigma,\varepsilon} \delta^{2\varepsilon} (\# F)\,\delta$. Pigeonholing over $\mathcal{U}$ (of cardinality $\sim \delta^{-(d-1)}\rho^{(d-1)/2}$) therefore yields an optimal direction $u_* \in \mathcal{U}$ with
\[
\Big|\bigcup_{t \in F} \Omega_t^\gamma(u_*)\Big| \;\gtrsim_{\Sigma,\varepsilon}\; \delta^{2\varepsilon} (\# F)\,\delta^d \rho^{-\frac{d-1}{2}}.
\]

Testing $\one_{U(u_*)}$ and letting $\varepsilon \to 0^+$ prove $\Psi_E(u,v) \le 0$ and hence $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}} \subset S(E)$. Finally, if $0 \in \Omega_\Sigma$ and $\rho_\Sigma(\gamma(s) - \gamma(t)) \le \kappa(t - s)$ ($\kappa < 1$), then $\dist(\partial(\gamma(s) + s\Omega_\Sigma), \partial(\gamma(t) + t\Omega_\Sigma)) \ge (1-\kappa)r_{\min}(t - s)$, so the slabs $\{\Omega_t^\gamma(u_*)\}_{t \in F}$ are pairwise disjoint and~\cite[Theorem~1.3(a)]{Le2026LA} holds without $\varepsilon$-loss.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:approach}\textup{(b)}]
All local, $R$-uniform, diagonal $L^p$, and global fractional sufficiency assertions follow from Propositions~\ref{prop:single-scale}, \ref{prop:2d-extension}, and~\ref{prop:global-frac}, together with local necessity from part~\textup{(a)}.

To complete the global chain in~\eqref{eq:sparse-char}, note first that $\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}} \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}$ by $R$-rescaling: for $(u,v) \in \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{frac}}$ and $R > 0$, setting $f_R(y) := f(y/R)$ and restricting $\mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma} f_R(Rx)$ to $t \in \mathcal{E} \cap [R, 2R]$ (where $t^{d(u-v)} \ge R^{d(u-v)}$) gives
\[
\|\mathcal{M}_{V_{\Gamma_R}}^{*,\Sigma} f\|_{L^q}
\;\le\; R^{-d(u-v) - dv} \|\mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma}\|_{L^p \to L^q} R^{du} \|f\|_{L^p}
\;=\; \|\mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma}\|_{L^p \to L^q} \|f\|_{L^p}
\]
uniformly in $R > 0$.

Conversely, if $(u,v) \in \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}$ with $C := \sup_{R > 0} \|\mathcal{M}_{V_{\Gamma_R}}^{*,\Sigma}\|_{L^p \to L^q} < \infty$, then the implicit constants in the necessity tests of part~\textup{(a)} applied to each $\mathcal{E}_R \subset [1,2]$ with shift $\Gamma_R$ depend only on $\Sigma$, $\varepsilon$, and $C$ (independently of $R$). Taking $\sup_{R > 0}$ before $\limsup_{\delta \to 0^+}$ and invoking Lemma~\ref{lem:metric-equiv} yield $(u,v) \in S(\mathcal{E})$, whence $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{unif}}} \subset S(\mathcal{E})$.

To verify sharpness of the $(1+L)^{v_0}$ scaling in~\eqref{eq:L-scaling}, take $E = [1,2]$, $\gamma(t) = L t e_1$, and $f = \one_{B(0, 1 + 2 M_\Sigma)}$: then $A_t^\Sigma f(x + L t e_1) = 1$ throughout the tube $\bigcup_{t \in [1,2]} B(-L t e_1, 1)$, whose Lebesgue measure is $\gtrsim_\Sigma 1 + L$, giving $\|\mathcal{M}_{V_{L t e_1}}^{*,\Sigma}\|_{L^{p_0,1} \to L^{q_0,\infty}} \gtrsim_\Sigma (1+L)^{v_0}$.

We next prove the multi-scale sparse domination identity in~\eqref{eq:sparse-char}. Fix a countable dense subset $\widetilde{\mathcal{E}} \subset \mathcal{E}$ and an increasing exhaustion by finite subsets $\widetilde{\mathcal{E}}_M \uparrow \widetilde{\mathcal{E}}$. For each $k \in \Z$, the vector-valued single-scale operator $(T_k f(x))_t := A_t^\Sigma f(x + \Gamma(t))\one_{t \in \widetilde{\mathcal{E}}_M \cap [2^k,2^{k+1}]}$ is translation-invariant and supported in $\{|z| \le 2(r_{\max} + L)2^k\}$.

For any $(u,v) \in \Int(S(\mathcal{E}))$, choosing $(u_1,v_1) \in \Int(S(\mathcal{E}))$ and interpolating with a decaying diagonal point as in Proposition~\ref{prop:global-frac} yields $\sup_k \|M_{\mathcal{E}_{2^k}}^{\Sigma,\Gamma_{2^k},j}\|_{L^p \to L^q} \lesssim 2^{-c j}$ ($c > 0$). For $h \in \R^d$, write $\Delta_h g(x) := g(x + h) - g(x)$ for the spatial difference operator, and let $\widetilde{P}_j$ be a widened Littlewood--Paley projection whose symbol equals $1$ on $\supp\chi_j$ and is supported in $\{|\xi| \le 4\}$ ($j = 0$) or $\{2^{j-2} \le |\xi| \le 2^{j+2}\}$ ($j \ge 1$). Together with the difference bound $\|\Delta_h \widetilde{P}_j\|_{L^p \to L^p} \lesssim \min(1, 2^j|h|)$, this verifies the uniform $\varepsilon$-regularity hypothesis
\[
\sum_{j \ge 0} \|M_{\mathcal{E}_{2^k}}^{\Sigma,\Gamma_{2^k},j}\|_{L^p \to L^q}\, \|\Delta_h \widetilde{P}_j\|_{L^p \to L^p} \;\lesssim\; |h|^{c/2}
\]
uniformly in $k$ and $M$. Applying Beltran--Roos--Seeger~\cite[Theorem~1.1, Corollary~1.2, and Remarks~(i)--(ii)]{BeltranRoosSeeger2024} and letting $M \to \infty$ by monotone convergence yield $\Phi(\Int(S(\mathcal{E}))) \subset \Int(\mathrm{Sp}[\mathcal{M}_{V_\Gamma}^{*,\Sigma}])$, which implies quantitative $A_{r/p_1} \cap \mathrm{RH}_{(p_2'/r)'}$ weighted bounds via Bernicot--Frey--Petermichl~\cite[Proposition~6.4]{BernicotFreyPetermichl2016}.

Conversely, suppose $(1/p_1, 1/p_2) = (u, 1 - v) \in \mathrm{Sp}^\circ[\mathcal{M}_{V_\Gamma}^{*,\Sigma}]$, so $u - v = 1/p_1 + 1/p_2 - 1 > 0$. For any measurable sets $U, W \subset \R^d$ with $\operatorname{diam}(U) \le D_0$ and $\dist(U, W) \ge c_5 > 0$, every cube $Q$ intersecting both $U$ and $W$ has side length $\ell(Q) \ge c_5/\sqrt{d}$ and satisfies $|Q|^{1 - 1/p_1 - 1/p_2} = |Q|^{-(u-v)}$. Grouping cubes of any $\frac{1}{2}$-sparse collection by dyadic side length yields $\Lambda^*_{p_1, p_2}(\one_U, \one_W) \lesssim_{d,D_0,c_5,u,v} |U|^u |W|^{1-v}$.

We now adapt the necessity tests of part~\textup{(a)} at scale $R$ (rescaled to $R = 1$, assuming $0 \in \Omega_\Sigma$ by the origin shift of Section~\ref{sec:osc}), choosing a sufficiently small constant $c_5 = c_5(\Sigma) > 0$ so that $\sigma_\Sigma(\{\omega \in \Sigma : |t\omega + \Gamma_R(t)| < 3c_5\}) \le \frac{1}{2}$ for every $t \in [1,2]$. First, fix $t_0 \in \mathcal{E}_R$ and set $U' := (t_0\Sigma \setminus B(-\Gamma_R(t_0), 3c_5))^{2\delta}$ (measure $\lesssim_\Sigma \delta$, $\operatorname{diam}(U') \lesssim_\Sigma 1$) and $W' := B(-\Gamma_R(t_0), \delta)$ (measure $\sim \delta^d$). For $\delta \le c_5/2$, we have $\dist(U', W') \ge c_5$ and $A_{t_0}^\Sigma \one_{U'}(\cdot + \Gamma_R(t_0)) \ge \frac{1}{2}$ on $W'$, so the separated sparse bound gives $|W'| \lesssim |U'|^u |W'|^{1-v}$ and hence $u \le d v$.

Next, testing $U = B(0, 2\delta)$ against $W := \{|x| \ge 2c_5\} \cap \bigcup_{t \in F}(-\Gamma_R(t) - t\Sigma)^{c_3\delta}$ ensures $\dist(U, W) \ge c_5$ (for $\delta \le c_5/2$) and forces $E_3(u,v) \le 0$.

To prove $\Psi_{\mathcal{E}}(u,v) \le 0$, restrict to $|J| \le c(L, c_5, \Sigma)$ and $\rho = \delta/|J| \le c_6(c_5, \Sigma)$ (the complementary regime $\rho \sim 1$ reduces to the $u \le d v$ bound just established). Fix $a_0 \in J$ and delete $\{|\Gamma_R(a_0) + a_0\omega| < 3 c_5\}$ from $\Sigma$, which removes at most half its surface area for $c_5 = c_5(\Sigma)$ small enough; then select $u_*$ from the subset $\mathcal{U}' \subset \mathcal{U}$ of the $c_4(\delta/\sqrt{\rho})$-net covering $\{\omega \in \Sigma : |\Gamma_R(a_0) + a_0\omega| \ge 3 c_5\}$.

Set $W_* := \bigcup_{t \in F} \Omega_t^{\Gamma_R}(u_*)$. Choosing $c(L, c_5, \Sigma)$ so that $|\Gamma_R(t) - \Gamma_R(a_0)| + |t - a_0|M_\Sigma \le c_5$ for all $t \in J$, and choosing $c_6(c_5, \Sigma)$ so that $|y| + |x + \Gamma_R(t) + t\omega(u_*)| \le c_5$ for all $y \in U(u_*)$ and $x \in \Omega_t^{\Gamma_R}(u_*)$ (using $|y| \lesssim_\Sigma \sqrt{\rho}$ and $\delta/\sqrt{\rho} = |J|\sqrt{\rho} \le \sqrt{\rho}$), guarantee $\dist(U(u_*), W_*) \ge c_5$ uniformly over $t \in F$. Applying the separated sparse bound therefore yields
\[
\rho^{\frac{d-1}{2}} |W_*|
\;\lesssim\; \int_{\R^d} \mathcal{M}_{V_{\Gamma_R}}^{*,\Sigma} \one_{U(u_*)} \cdot \one_{W_*}
\;\lesssim\; |U(u_*)|^u |W_*|^{1-v},
\]
which rearranges to $\rho^{(d-1)/2} |W_*|^v \lesssim |U(u_*)|^u$, recovers $(u,v) \in S(\mathcal{E})$, and completes~\eqref{eq:sparse-char}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:approach}\textup{(c)}]
For~\textup{(i)}, to pack $M_k \sim \delta_k^{1 - 1/\kappa}$ disjoint $\delta_k$-balls inside a single $\delta_k$-time interval while keeping $\gamma$ $\kappa$-H\"older, we need a unit-step lattice path obeying $|p(i) - p(j)|_2 \lesssim |i - j|^{1/d}$. We construct by induction on $m \ge 1$ a family of bijections $p_{\mathbf{x},\mathbf{y}}^{(m)} : \{0,\dots, 2^{dm}-1\} \to \{0,\dots, 2^m - 1\}^d$ for every pair $\mathbf{x},\mathbf{y} \in \{0,1\}^d$ of opposite parity ($\sum x_i \not\equiv \sum y_i \pmod 2$), starting at $(2^m - 1)\mathbf{x}$, ending at $(2^m - 1)\mathbf{y}$, moving by unit coordinate steps $|p(i+1) - p(i)|_1 = 1$, and obeying $|p(i) - p(j)|_2 \le 4\sqrt{d}|i - j|^{1/d}$.

For $m = 1$, we construct a Hamiltonian path between any opposite-parity pair $(\mathbf{x},\mathbf{y})$ in $\{0,1\}^d$ by induction on $d \ge 2$: for $d = 2$ opposite-parity vertices are adjacent; for $d \ge 3$, choose a coordinate $c$ with $x_c \ne y_c$, pick $\mathbf{w} \in \{\mathbf{z} \in \{0,1\}^d : z_c = x_c\}$ of opposite parity to $\mathbf{x}$, let $\mathbf{w}'$ flip coordinate $c$ of $\mathbf{w}$ (so $\mathbf{w}' \in \{\mathbf{z} \in \{0,1\}^d : z_c = y_c\}$ has opposite parity to $\mathbf{y}$), and concatenate inductive Hamiltonian paths $\mathbf{x} \to \mathbf{w}$ in $\{z_c = x_c\}$ and $\mathbf{w}' \to \mathbf{y}$ in $\{z_c = y_c\}$ across the edge $(\mathbf{w}, \mathbf{w}')$.

Given $m \ge 2$, partition $\{0,\dots,2^m - 1\}^d$ into $2^d$ subcubes $Q_\epsilon := 2^{m-1}\epsilon + \{0,\dots,2^{m-1}-1\}^d$ ordered by a Gray path $\epsilon_0,\dots,\epsilon_{2^d-1}$ from $\epsilon_0 = \mathbf{x}$ to $\epsilon_{2^d-1} = \mathbf{y}$. Set $a_0 := \mathbf{x}$; for each $0 \le r \le 2^d - 2$, let $c_r$ be the unique coordinate where $\epsilon_r$ and $\epsilon_{r+1}$ differ, pick $b_r \in \{0,1\}^d$ with $(b_r)_{c_r} = 1 - (\epsilon_r)_{c_r}$ and opposite parity to $a_r$ (possible since $d \ge 2$), and define $a_{r+1}$ by flipping coordinate $c_r$ of $b_r$.

Then the exit vertex of $Q_{\epsilon_r}$ and the entry vertex of $Q_{\epsilon_{r+1}}$ differ by $1$ in coordinate $c_r$ and $0$ elsewhere, and by induction $a_{2^d - 1}$ has the same parity as $\mathbf{x}$ (hence opposite to $\mathbf{y}$). Setting $b_{2^d - 1} := \mathbf{y}$ and concatenating $p_{a_r,b_r}^{(m-1)}$ inside each $Q_{\epsilon_r}$ completes the induction. If $2^{d(s-1)} \le j - i < 2^{ds}$ ($s \ge 1$), then $i$ and $j$ lie in at most two consecutive $2^{ds}$-blocks, so $p(i)$ and $p(j)$ lie in two adjacent subcubes of side $2^s$, whence $|p(i) - p(j)|_2 \le 2\sqrt{d}\, 2^s \le 4\sqrt{d}|i - j|^{1/d}$.

Now fix $\kappa \in [\frac{1}{d}, 1)$. On the disjoint intervals $I_k := [1 + 2^{-k}, 1 + 2^{-k} + \delta_k]$ with $\delta_k := 2^{-k-2}$ ($k \ge 3$), choose $m_k \ge 1$ so that $M_k := 2^{d m_k} \sim \delta_k^{1 - 1/\kappa}$ (note $M_k \to \infty$ since $\kappa < 1$, and $2^{m_k}\delta_k \sim \delta_k^{(d + 1 - 1/\kappa)/d} \le \delta_k^\kappa$ because $\frac{d + 1 - 1/\kappa}{d} - \kappa = \frac{(1-\kappa)(d\kappa - 1)}{d\kappa} \ge 0$). Setting $p^{(m_k)} := p_{\mathbf{0}, e_1}^{(m_k)}$, map the $M_k$ equally spaced grid points in $I_k$ to $4\delta_k p^{(m_k)}(i)$ via piecewise linear interpolation, and join consecutive $I_k$ linearly.

To verify the $\kappa$-H\"older bound on $I_k$, observe first that inside each subsegment of length $\delta_k/M_k \sim \delta_k^{1/\kappa}$ the linear slope is $4 M_k \sim \delta_k^{1 - 1/\kappa}$, so $|t - s| \le \delta_k/M_k$ gives $|\gamma(t) - \gamma(s)| \le 4 M_k (\delta_k/M_k)^{1-\kappa} |t - s|^\kappa \lesssim |t - s|^\kappa$. Between points in $I_k$ with $|t - s| \ge \delta_k/M_k \sim \delta_k^{1/\kappa}$, the discrete bound $|p(i) - p(j)|_2 \lesssim |i - j|^{1/d}$ gives $|\gamma(t) - \gamma(s)| \lesssim \delta_k (M_k \delta_k^{-1}|t - s|)^{1/d} \sim \delta_k^{1 - 1/(\kappa d)} |t - s|^{1/d} \lesssim |t - s|^\kappa$, since $\frac{1}{d} - \kappa \le 0$ and $|t - s| \gtrsim \delta_k^{1/\kappa}$.

Across distinct intervals $I_k, I_{k'}$ ($k < k'$, separated by at least $\delta_k$) and their connecting linear bridges, $\max_{I_k} |\gamma| \lesssim 2^{m_k}\delta_k \lesssim \delta_k^\kappa$ preserves the $\kappa$-H\"older bound on all of $[1,2]$.

Now set $t_k := 1 + 2^{-k}$ and test $f_k := \one_{(t_k\Sigma)^{C_\Sigma\delta_k}}$ on the union of the $M_k$ disjoint $\delta_k$-balls centered at $-4\delta_k p^{(m_k)}(i)$ (measure $\sim M_k \delta_k^d \sim \delta_k^{d + 1 - 1/\kappa}$, where $\mathcal{M}_{V_\gamma}^{*,\Sigma} f_k \gtrsim 1$). This yields $\delta_k^{(d + 1 - 1/\kappa)v} \lesssim \delta_k^u$, forcing $u \le (d + 1 - \frac{1}{\kappa})v$. For $\kappa \in (0, \frac{1}{d}]$, reusing the $\kappa = \frac{1}{d}$ construction ($M_k = 2^{d m_k} \sim \delta_k^{1 - d}$) produces a $\frac{1}{d}$-H\"older---hence $\kappa$-H\"older---curve on $[1,2]$ with $M_k \delta_k^d \sim \delta_k$, forcing $u \le v$ and thus $u = v$.

For the Cantor--Lebesgue staircase on a $\beta$-dimensional Cantor set $E_\beta \subset [1,2]$ ($\beta \in (0,1)$, $\mathcal{L}^1(E_\beta) = 0$), rotate $\Sigma$ so that $\omega_0 \in \operatorname{argmax}_\Sigma |\omega|$ equals $M_\Sigma e_1$. Because $\omega_0$ maximizes $|\omega|$ on $\Sigma$, the outward unit normal at $\omega_0$ is $e_1$, so near $\omega_0$ the hypersurface $\Sigma$ is a smooth graph $\omega_1 = \phi(\omega')$ ($|\omega'| \le \eta_0$) with $\phi(0) = M_\Sigma > 0$ and $\nabla\phi(0) = 0$. Define $\gamma(t) := g(t) e_1$, where $g : [1,2] \to [0,1]$ is the nondecreasing $\beta$-H\"older Cantor--Lebesgue function satisfying $g(1) = 0$, $g(2) = 1$, $g(E_\beta) = [0,1]$, and constant on each gap of $[1,2] \setminus E_\beta$.

Choose $c_\Sigma > 0$ small enough that $|-t^{-1} x'| \le \eta_0$ for all $|x'| \le c_\Sigma$ and $t \in [1,2]$, define $h_{x'}(t) := t\phi(-t^{-1} x')$, and shrink $c_\Sigma$ if necessary so that $h_{x'}'(t) > 0$ on $[1,2]$. Then $F_{x'}(t) := -g(t) - h_{x'}(t)$ is continuous and strictly decreasing on $[1,2]$ with total range $1 + (h_{x'}(2) - h_{x'}(1))$, and maps the gaps of $[1,2] \setminus E_\beta$ to pairwise disjoint open intervals of total length $\int_{[1,2]\setminus E_\beta} h_{x'}'(t)\,dt = h_{x'}(2) - h_{x'}(1)$, leaving $\mathcal{L}^1(F_{x'}(E_\beta)) = 1$.

By Fubini's theorem, the set $\Omega := \{(x_1, x') \in \R^d : |x'| \le c_\Sigma,\, x_1 \in F_{x'}(E_\beta)\}$ has $d$-dimensional Lebesgue measure $\sim_\Sigma 1$. For every $x = (x_1, x') \in \Omega$, choosing $t \in E_\beta$ with $x_1 = -g(t) - t\phi(-t^{-1} x')$ places $0 = x + \gamma(t) + t\omega$ on $x + \gamma(t) + t\Sigma$ at $\omega = (\phi(-t^{-1} x'), -t^{-1} x') \in \Sigma$, so testing $f_\delta = \one_{B(0, 2\delta)}$ gives $\mathcal{M}_{V_\gamma}^{*,\Sigma} f_\delta(x) \gtrsim_\Sigma \delta^{d-1}$ on $\Omega$. Hence $\delta^{d-1} \cdot 1^v \lesssim_\Sigma \delta^{d u}$, forcing $u \le \frac{d-1}{d}$ (cutting $Q_{2,\beta}$ out of $\overline{\mathcal{T}_{V_\gamma}^{*,\Sigma}}$).

For~\textup{(ii)}, fix $t_0 \in E$ and test $f_\delta = \one_{(t_0\Sigma)^{2\delta}}$ (measure $\sim \delta$). Then $A_{t_0}^\Sigma f_\delta(x + w) = 1$ for all $x \in (-U)^\delta$, whose measure is $\gtrsim \delta^d N(U, \delta)$. Taking $\limsup_{\delta \to 0^+}$ gives $(d - s)v \ge u$. If $B(w_0, r) \times \{t_0\} \subset V$, testing the same $f_\delta = \one_{(t_0\Sigma)^{2\delta}}$ on $B(-w_0, \frac{r}{2})$ (where setting $w := -x \in B(w_0, r)$ gives $A_{t_0}^\Sigma f_\delta(x + w) = 1$, or equivalently applying $u \le (d - s)v$ to $U = \overline{B(w_0, \frac{r}{2})}$ with $s = d$) yields $1 \lesssim \delta^u$, forcing $u = 0$ and hence $u = v = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:approach}\textup{(d)}]
We verify geometry and necessity, constant-shift collapse, the upper half $\{\gamma \ge 0\}$, the lower half $\{\gamma < 0\}$ for timelike and linear origin-touching graphs, and the Cantor-packing counterexample~\eqref{eq:cantor-wedge}.

\emph{Geometry of $\mathcal{W}(\mathcal{E})$ and universal necessity.} By~\cite[Lemma~2.1]{Le2026LA}, $\nu_{\mathcal{E}}^\sharp$ is convex, nondecreasing, and $1$-Lipschitz, making $G_{\mathrm{ball}}, F_0, F_1, F_2$ in~\eqref{eq:W-faces} jointly convex in $(u,v,\gamma)$ via the perspective convexity of $(v,\alpha) \mapsto v\nu_{\mathcal{E}}^\sharp(\alpha/v)$.

Furthermore, $1$-Lipschitzness of $\nu_{\mathcal{E}}^\sharp$ implies $\gamma \ge u - dv$ on $\mathcal{W}_+(\mathcal{E})$, $F_1 \le F_2$ when $u + v \le 1$, and $F_0 \le F_2$ when $\gamma \le 0$. For $\gamma \in [0, d-1)$, the pair of inequalities $G_{\mathrm{ball}} \le 0$ and $F_0 \le 0$ holds if and only if $(1 - \frac{\gamma}{d-1})^{-1}(u,v) \in S(\mathcal{E})$. Since all four inequalities hold strictly at $(\frac{1}{10}, \frac{1}{12}, 0)$, $\mathcal{W}(\mathcal{E})$ is a compact convex body with $\overline{\Int(\mathcal{W}(\mathcal{E}))} = \mathcal{W}(\mathcal{E})$.

To verify necessity of $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \subset \mathcal{W}(\mathcal{E})$, assume $0 \in \Omega_\Sigma$ by the origin shift of Section~\ref{sec:osc} for the universal bounds (which leaves $\mathcal{M}_{V_\Gamma, d(u-v)}^{*,\Sigma}$ unchanged and preserves the non-tangential $L$-Lipschitz hypothesis), rescale to $R = 1$, and apply five scale-$1$ weighted tests on $\mathcal{E}_R$. First, shifting the test of part~\textup{(a)} by $100(M_\Sigma + L)e_1$ makes $|x| \sim |y| \sim 1$ and forces $(u,v) \in S(\mathcal{E})$.

Second, testing $f = \one_{\{\delta \le |y| \le 2\delta\}}$ against $x$ on the far part $\{|x| \ge \frac{1}{4} r_{\min}\}$ of $\bigcup_{t \in F} (-\Gamma_R(t) - t\Sigma)^{c\delta}$ via~\eqref{eq:arb-shift-union} yields $G_{\mathrm{ball}}(u,v,\gamma) \le 0$ for every non-tangential $L$-Lipschitz $\Gamma$, while testing $f = \one_{B(0, \delta)}$ at $(0,0)$ yields $\gamma \le d - 1$.

Conversely, at $(u,v) = (0,0)$, if $\gamma < 0$ then fix $t_0 \in \mathcal{E}_R$, put $B_0 := B(0, 10(M_\Sigma + L))$, and test $f(y) := |y|^{-\gamma}\one_{B_0}(y)$ (which obeys $\||y|^\gamma f\|_{L^\infty} = 1$). Since $x + \Gamma_R(t_0) + t_0\Sigma \subset B_0$ for $|x| \le M_\Sigma$ and $t_0\Sigma$ stays $\gtrsim_\Sigma 1$ away from $-(x + \Gamma_R(t_0))$ on a fixed positive fraction of $\sigma_\Sigma$, we obtain $|x|^\gamma A_{t_0}^\Sigma f(x + \Gamma_R(t_0)) \ge c_0 |x|^\gamma \to \infty$ as $x \to 0$, forcing $\gamma \ge 0$.

Third, shrinking $|J| \le c(L,\Sigma)$ so that $|\Gamma_R(t) - \Gamma_R(a_0)| + |t - a_0|M_\Sigma \le \frac{1}{8} r_{\min}$ for all $t \in J$, restrict the $c_4(\delta/\sqrt{\rho})$-net $\mathcal{U}$ from part~\textup{(a)} to the subset $\mathcal{U}' \subset \mathcal{U}$ covering the half of $\Sigma$ where $|\Gamma_R(t) + t\omega(u_*)| \ge \frac{1}{4} r_{\min}$ for all $t \in \mathcal{E}_R \cap J$.

For each $u_* \in \mathcal{U}'$, let $U(u_*)$ be the annular curved cap centered at $0$ along $a_0(\Sigma - \omega(u_*))$ of thickness $2\delta$ and tangential radius $\frac{1}{4} c_\Sigma\sqrt{\rho} \le |y'| \le \frac{1}{2} c_\Sigma\sqrt{\rho}$ (so $|y| \sim \sqrt{\rho}$ and $|U(u_*)| \sim \delta\rho^{(d-1)/2}$), and let $\Omega_t^{\Gamma_R}(u_*)$ be the shifted dual cap-slab centered at $-\Gamma_R(t) - t\omega(u_*)$ of thickness $c_3\delta$ and tangential radius $c_4\delta/\sqrt{\rho}$ (so $|x| \sim 1$).

Setting $S_{t/2}^* := \frac{1}{2}\bigcup_{u_* \in \mathcal{U}'} \Omega_t^{\Gamma_R}(u_*)$, rescaling by $1/2$ maps $t \in F$ into $[\frac{1}{2}, 1]$. Applying~\eqref{eq:arb-shift-union} at scale $\delta/2$ to $S_{t/2}^*$, pigeonholing an optimal direction $u_* \in \mathcal{U}'$ (with $\#\mathcal{U}' \le \#\mathcal{U} \sim \delta^{-(d-1)}\rho^{(d-1)/2}$), and testing $f = \one_{U(u_*)}$ yield $F_0(u,v,\gamma) \le 0$ for every non-tangential $L$-Lipschitz $\Gamma$.

Under~\textup{(iii)} ($0 \in \Omega_\Sigma$ and either strictly $\Sigma$-timelike $\Gamma$ or $\Gamma(t) = -t\omega_0$), pick $\omega_1 \in \Sigma$ with $p_0 := \Gamma_R(a_0) + a_0\omega_1 \ne 0$ (so $|p_0| \sim 1$). Testing the unshifted Knapp cap $U$ centered at $p_0$ ($|y| \sim 1$) against disjoint dual slabs near $x = 0$ ($|x| \sim |J|$) yields $F_2(u,v,\gamma) \le 0$.

Similarly, let $U$ be a curved cap along $\Gamma_R(a_0) + a_0\Sigma$ centered at $p_0$, of thickness $2\delta$ and tangential radius $c\delta/|J|$ ($|y| \sim 1$, $|U| \sim \delta^d |J|^{-(d-1)}$). For each $t \in F$, let $\Omega_t$ be the annular curved dual slab along $p_0 - \Gamma_R(t) - t\Sigma$ of thickness $c\delta$ and tangential radius $\frac{1}{2} c|J| \le |x'| \le c|J|$ ($|x| \sim |J|$, $|\Omega_t| \sim \delta|J|^{d-1}$).

Across radius $c\delta/|J|$, the curvature mismatch between $t\Sigma$ and $a_0\Sigma$ is $O(|J|(\delta/|J|)^2) = O(\delta^2/|J|) \le O(\delta)$ (for all $\delta \le |J| \le 1$) and the tangent-plane tilt mismatch is $O(|J|\cdot \delta/|J|) = O(\delta)$, so $A_t^\Sigma\one_U(\cdot + \Gamma_R(t)) \gtrsim (\delta/|J|)^{d-1}$ on $\Omega_t$. Testing $\one_U$ against the pairwise disjoint slabs $\{\Omega_t\}_{t \in F}$ yields $F_1(u,v,\gamma) \le 0$. In particular, $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \cap \{\gamma \ge 0\} \subset \mathcal{W}(\mathcal{E}) \cap \{\gamma \ge 0\}$ universally, and $\overline{\mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}} \subset \mathcal{W}(\mathcal{E})$ under~\textup{(iii)}.

\emph{Constant-shift collapse~\textup{(i)}.} Suppose $\Gamma(t) \equiv w_0 \ne 0$ and choose $t_k \in \mathcal{E}$ with $t_k \to 0^+$. Testing a smooth bump around $B(t_k\omega_1, c t_k)$ ($|y| \sim t_k$) on $B(-w_0, \frac{c}{2} t_k)$ ($|x| \sim 1$) gives $t_k^{-\gamma} \lesssim 1$, hence $\gamma \le 0$. Reversing roles with a bump around $B(w_0 + t_k\omega_1, c t_k)$ ($|y| \sim 1$) on $B(0, \frac{c}{2} t_k) \setminus B(0, \frac{c}{4} t_k)$ ($|x| \sim t_k$) gives $t_k^\gamma \lesssim 1$, hence $\gamma \ge 0$.

\emph{Universal upper half $\{\gamma \ge 0\}$~\textup{(ii)}.} Assume $0 \in \Omega_\Sigma$ (by the Section~\ref{sec:osc} origin shift) and pick $M_0 > 0$ with $|\Gamma(t) + t\omega| \le M_0 t$ for all $t \in \mathcal{E}$ and $\omega \in \Sigma$; fix $C_0 \in \Z$ with $2^{C_0} \ge 32\max(1, M_0)$. At $(0,0,\gamma)$ with $\gamma \in [0, d-1)$, integrating $|y|^{-\gamma}$ over $x + \Gamma(t) + t\Sigma$ gives $\int_\Sigma |x + \Gamma(t) + t\omega|^{-\gamma}\,d\sigma_\Sigma(\omega) \lesssim_{\Sigma,\gamma} (|x| + t)^{-\gamma} \le |x|^{-\gamma}$, proving $\{(0,0)\} \times [0, d-1) \subset \mathcal{T}_{V_\Gamma}^{*,\Sigma,\mathrm{pw}}$. The hyperplane $\gamma = 0$ is Proposition~\ref{prop:global-frac}\textup{(b)}.

Now fix $(u,v,\gamma) \in [\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\})] \cap \{\gamma > 0\}$, so $\gamma \in (0, d - 1)$ and $(1 - \frac{\gamma}{d-1})^{-1}(u,v) \in \Int(S(\mathcal{E})) \cup (Q_1, Q_{2,\beta})$. Decompose $\R^d \setminus \{0\} = \bigsqcup_{k \in \Z} A_k$ with $A_k := \{2^k \le |x| < 2^{k+1}\}$, introduce $d\mu(x) := |x|^{-d} dx$, and set $g(y) := |y|^{\gamma + du}|f(y)|$, so $\||y|^\gamma f\|_{L^p(dy)} = \|g\|_{L^p(d\mu)}$.

Split into $l \ge k - C_0$ and $l < k - C_0$ for $x \in A_k$ and $y \in A_l$. On the near/far-input region $l \ge k - C_0$, since $\gamma > 0$, we have $|x|^\gamma |y|^{-\gamma} \lesssim 2^{-\gamma(l - k)}$; applying Proposition~\ref{prop:global-frac}\textup{(b)} to each input annulus $f\one_{A_l}$ at $(u,v) \in \Int(S(\mathcal{E})) \cup (Q_1, Q_{2,\beta})$ and summing over $l \ge k - C_0$ via Young's inequality on $\Z$ (using $\ell^p \hookrightarrow \ell^q$) bound this part in $L^p(d\mu) \to L^q(d\mu)$.

On the small-input region $l = k - m$ with $m > C_0$, the support condition $x + \Gamma(t) + t\omega \in A_{k-m}$ forces $t \ge 2^{k - C_1(M_0)}$ for a constant $C_1(M_0)$. For $r \ge -C_1(M_0)$, define
\[
S_{k,m,r} h(x) := \one_{A_k}(x) \sup_{t \in \mathcal{E} \cap [2^{k+r}, 2^{k+r+1}]} |A_t^\Sigma(h\one_{A_{k-m}})(x + \Gamma(t))|.
\]
Because $A_{k-m} \subset B(0, 2^{k-m+1})$ intersects every sphere of radius $t \sim 2^{k+r}$ in surface measure $O(2^{-(m+r)(d-1)})$, we have $\|S_{k,m,r}\|_{L^\infty \to L^\infty} \lesssim 2^{-(m+r)(d-1)}$. Choose $\tilde{\theta} \in (0, 1 - \frac{\gamma}{d-1})$ so close to $1 - \frac{\gamma}{d-1}$ that $\tilde{\theta}^{-1}(u,v) \in \Int(S(\mathcal{E})) \cup (Q_1, Q_{2,\beta})$. Interpolating $S_{k,m,r}$ between $(0,0)$ (weight $1 - \tilde{\theta}$, norm $\lesssim 2^{-(m+r)(d-1)}$) and $\tilde{\theta}^{-1}(u,v)$ (weight $\tilde{\theta}$, norm $\lesssim 2^{(k+r)d(\tilde{\theta}^{-1}v - \tilde{\theta}^{-1}u)}$ by $R$-uniform boundedness) yields, after multiplying by $|x|^\gamma 2^{(k+r)d(u-v)} |y|^{-\gamma} \sim 2^{m\gamma + (k+r)d(u-v)}$, an $L^p(A_{k-m}, d\mu) \to L^q(A_k, d\mu)$ norm bounded by
\[
C\, 2^{-m((1 - \tilde{\theta})(d-1) - \gamma) - r(1 - \tilde{\theta})(d-1)}.
\]
Since $(1 - \tilde{\theta})(d-1) > \gamma > 0$, summing over $r \ge -C_1(M_0)$ and $m > C_0$ (with $\ell^p_k \hookrightarrow \ell^q_k$) completes~\eqref{eq:pw-upper}.

\emph{Lower half $\{\gamma < 0\}$ for strictly $\Sigma$-timelike $\Gamma$~\textup{(iii)}.} Assume $0 \in \Omega_\Sigma$ and $\rho_\Sigma(\Gamma(s) - \Gamma(t)) \le \kappa(t - s)$ for all $0 \le s < t$ in $\mathcal{E} \cup \{0\}$ ($\kappa \in [0,1)$, $\Gamma(0) = 0$). Then $\Gamma$ is non-tangential $L$-Lipschitz with $L = \kappa r_{\max}$, and the nested convex bodies $D(t) := \Gamma(t) + t\overline{\Omega_\Sigma}$ satisfy $\dist(\partial D(s), \partial D(t)) \ge (1-\kappa)r_{\min}(t - s)$ for all $0 \le s < t$. In particular, every $z \in \Gamma(t) + t\Sigma$ obeys $(1-\kappa)r_{\min} t \le |z| \le (1+\kappa)r_{\max} t$.

Fix $(u,v,\gamma) \in [\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\})] \cap \{\gamma < 0\}$, pick $\eta > 0$ small enough that $\gamma_{\mathrm{sh}} := \gamma - \eta < 0$ keeps $(u,v,\gamma_{\mathrm{sh}})$ strictly inside the same open set, and choose $C_0 \in \Z$ with $2^{C_0} \ge 32\max(\frac{r_{\max}}{(1-\kappa)r_{\min}}, \frac{1}{(1-\kappa)r_{\min}}, (1+\kappa)r_{\max})$. Split into $\{l \le k + C_0\}$ and $\{l > k + C_0\}$ ($x \in A_k$, $y \in A_l$). On $\{l \le k + C_0\}$, since $\gamma < 0$, we have $|x|^\gamma |y|^{-\gamma} \lesssim 2^{|\gamma|(l - k)}$, so Proposition~\ref{prop:global-frac}\textup{(b)} and Young's inequality on $\Z$ bound this part directly.

On $\{l > k + C_0\}$, set $m := l - k > C_0$. Because $x \in A_k$ and $y \in A_l$ force $t \sim 2^l$, partitioning by dyadic blocks $2^r \le t < 2^{r+1}$, applying $2^r$-scaling, and using $\ell^p_r \hookrightarrow \ell^q_r$ reduce the proof to showing a uniform bound
\begin{equation}\label{eq:lower-half-target}
2^{-m\gamma_{\mathrm{sh}}} \big\|\one_{A_{-m}} \mathcal{M}_{V_{\Gamma_R}}^{*,\Sigma} g\big\|_{L^q(\R^d)} \;\lesssim\; \|g\|_{L^p(\mathcal{U})} \qquad (\forall R > 0,\; m > C_0)
\end{equation}
for $\supp g \subset \mathcal{U} := \{\frac{1}{8}(1-\kappa)r_{\min} \le |y| \le 8(1+\kappa)r_{\max}\}$, since $2^{-m\gamma} = 2^{-m\eta} 2^{-m\gamma_{\mathrm{sh}}}$ then sums over $m > C_0$.

The smooth Fourier Littlewood--Paley projections used in Sections~\ref{sec:osc}--\ref{sec:global-frac} do not suffice here: their non-compact Schwartz tails smear across the $2^{-m}$-separated timelike arrival-time shells and break spatial decoupling at scale $2^{-m}$.

We therefore use the compactly supported resolution of Seeger and Tao~\cite[Lemma~2.1]{SeegerTao2001}. Setting $c_0 := \frac{1}{200}(1-\kappa)r_{\min}$, let $\psi_j, \widetilde{\psi}_j \in C_c^\infty(\R^d)$ ($j \ge 0$) be localized kernels supported in $B(0, c_0 2^{-j})$ such that $\widetilde{\psi}_j$ has $2d + 10$ vanishing moments for $j \ge 1$, and define $L_j g := \psi_j * g$, so that $g = \sum_{j=0}^\infty \widetilde{\psi}_j * L_j g$. For $j > m$, the compact support radius $c_0 2^{-j} \ll (1-\kappa)r_{\min} 2^{-m}$ preserves crisp shell decoupling, while the vanishing moments still give rapid decay when re-expanding into Fourier annuli $\check{\chi}_\ell$.

Put $M_E^{(j)} h(x) := \sup_{t \in E} |A_t^\Sigma(\widetilde{\psi}_j * h)(x + \Gamma_R(t))|$. We claim that for every $\varepsilon > 0$,
\begin{equation}\label{eq:lower-half-piece}
2^{-m\gamma_{\mathrm{sh}}} \big\|\one_{A_{-m}} M_{\mathcal{E}_R}^{(j)} h\big\|_{L^q(\R^d)} \;\lesssim_\varepsilon\; 2^{j\varepsilon} \|h\|_{L^p(\mathcal{U})} \qquad (j \ge 0,\; m > C_0).
\end{equation}
Once~\eqref{eq:lower-half-piece} holds throughout an open neighborhood of $(u,v,\gamma_{\mathrm{sh}})$, interpolating a slightly shifted point with the decaying diagonal point $(\frac{1}{5}, \frac{1}{5}, 0)$ ($d = 2$, via~\eqref{eq:2d-L5}) or $(\frac{1}{2}, \frac{1}{2}, 0)$ ($d \ge 3$, via Lemma~\ref{lem:q-ftc}\textup{(b)}) replaces $2^{j\varepsilon}$ by $2^{-c j}$ ($c > 0$), so Minkowski's inequality over $j \ge 0$ yields~\eqref{eq:lower-half-target}.

To prove~\eqref{eq:lower-half-piece}, handle $0 \le j \le m$ first: by Lemma~\ref{lem:q-ftc}\textup{(b)}, $\|M_{\mathcal{E}_R}^{(j)} h\|_{L^\infty} \lesssim 2^{ju}\|h\|_{L^p}$ (since the kernel $\int_\Sigma \widetilde{\psi}_j(\cdot + t\omega)\,d\sigma_\Sigma(\omega)$ has $L^1$-norm $\lesssim 1$ and $L^\infty$-norm $\lesssim 2^j$). Multiplying by $|A_{-m}|^v \sim 2^{-mdv}$ and $2^{-m\gamma_{\mathrm{sh}}}$ gives
\begin{equation}\label{eq:low-freq-pw}
2^{-m\gamma_{\mathrm{sh}}} \|\one_{A_{-m}} M_{\mathcal{E}_R}^{(j)} h\|_{L^q}
\;\lesssim\; 2^{-m(\gamma_{\mathrm{sh}} - (u - dv)) - (m - j)u} \|h\|_{L^p}
\;\le\; \|h\|_{L^p},
\end{equation}
because $\gamma_{\mathrm{sh}} > u - dv$ on $\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\})$.

For $j > m$, define the timelike arrival-time functional $\tau_\Gamma(y) := \inf\{t > 0 : y \in \Gamma_R(t) + t\overline{\Omega_\Sigma}\}$. Partition $\mathcal{E}_R = \bigsqcup_\mu E_{m,\mu}$ into intervals $I_{m,\mu}$ of length $2^{-m}$. By the shell separation bound $\dist(\partial D_R(s), \partial D_R(t)) \ge (1-\kappa)r_{\min}(t - s)$, any $x \in A_{-m}$ and $t \in E_{m,\mu}$ interact only with points $y$ in the $O_{\Sigma,\kappa}(1)$-overlapping shells
\[
U_{m,\mu} := \Big\{y \in \R^d : \dist\big(\tau_\Gamma(y), I_{m,\mu}\big) \le \frac{4}{(1-\kappa)r_{\min}} 2^{-m}\Big\}.
\]

Setting $h_\mu := h\one_{U_{m,\mu}}$ and using $\ell^p \hookrightarrow \ell^q$ decouples the operator to
\[
\sup_\mu \, 2^{-m\gamma_{\mathrm{sh}}} \big\|\one_{A_{-m}} M_{E_{m,\mu}}^{(j)} h_\mu\big\|_{L^q}.
\]
Expanding $\widetilde{\psi}_j = \sum_{\ell=0}^\infty \check{\chi}_\ell * \widetilde{\psi}_j$ incurs rapid weights $2^{-(2d+10)|j-\ell|}$; pieces with $\ell \le m$ obey~\eqref{eq:low-freq-pw} and decay exponentially in $j - m$. On each piece $\ell > m$, restricting to the $2^{-m}$-length subinterval $E_{m,\mu}$ extracts a smallness factor $2^{-m(c-\alpha)}$ at the cost of raising the Legendre--Assouad slope from $\alpha$ to $c$, which cancels the negative-weight blowup $2^{-m\gamma_{\mathrm{sh}}}$ and shifts $\alpha(u,v)$ to the weighted slopes $\alpha_1^{\mathrm{pw}}$ and $\alpha_2^{\mathrm{pw}}$ in~\eqref{eq:W-faces}. Specifically, for every $c \ge \alpha \ge 0$ we have the localized covering bound
\begin{equation}\label{eq:loc-cov}
\Lambda_{2^{-\ell}}^{(E_{m,\mu})}(\alpha) \;\le\; 2^{-m(c-\alpha)} \Lambda_{2^{-\ell}}^{(\mathcal{E}_R)}(c) \;\le\; 6 A_{\mathcal{E}}(c,\eta')\, 2^{\ell(\nu_{\mathcal{E}}^\sharp(c)+\eta') - m(c-\alpha)},
\end{equation}
where the second inequality uses Lemma~\ref{lem:metric-equiv}.

We now bound each piece $\ell > m$ across four exhaustive regimes of $(u,v)$: $u + v \ge 1$; $u + v < 1$ with $u \ge \frac{1}{2}$; $u < \frac{1}{2}$ in $d \ge 3$; and $u < \frac{1}{2}$ in $d = 2$.

When $u + v \ge 1$, restrict Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} at $q = 1$ to $x \in A_{-m}$: since every sphere $t\Sigma$ intersects an $O(2^{-m})$-ball in surface measure $O(2^{-m(d-1)})$, Tonelli's theorem yields $\|\one_{A_{-m}} M_{E_{m,\mu}}^{\Sigma,\Gamma_R,\ell}\|_{L^1 \to L^1} \lesssim 2^{-m(d-1)} N(E_{m,\mu}, 2^{-\ell})$. Interpolating $(1,1)$ (weight $u + v - 1$), $(1,0)$ (weight $u - v$), and $(\frac{1}{2},\frac{1}{2})$ (weight $2(1 - u)$) via~\eqref{eq:loc-cov} with $\alpha = 0$ and $c = \max(\alpha_1^{\mathrm{pw}}, 0)$ (recalling $N(E_{m,\mu}, 2^{-\ell}) = \Lambda_{2^{-\ell}}^{(E_{m,\mu})}(0)$ and $\nu_{\mathcal{E}}^\sharp(\alpha) = \beta_{\mathcal{E}}$ for $\alpha \le 0$) gives $2^{\ell(F_1(u,v,\gamma_{\mathrm{sh}}) + \eta' v)} \le 1$.

When $u + v < 1$ and $u \ge \frac{1}{2}$, we have $\alpha_2^{\mathrm{pw}} = \alpha(u,v) - \gamma_{\mathrm{sh}}/v > \alpha(u,v) > 0$. Applying Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-weak} at $(\frac{1}{2}, \frac{v}{2(1-u)})$ interpolated with $(1,0)$ when $u > \frac{1}{2}$ (and interpolating~\eqref{eq:ttstar-weak} at $v_\pm = v \pm \delta$ when $u = \frac{1}{2}$) via~\eqref{eq:loc-cov} with $c = \alpha_2^{\mathrm{pw}}$ yields $2^{\ell(F_2(u,v,\gamma_{\mathrm{sh}}) + \eta' v)} \le 1$.

When $u < \frac{1}{2}$ and $d \ge 3$, interpolate $(0,0,0)$ (weight $1 - 2u$) with $P' := \frac{1}{2u}(u,v,\gamma_{\mathrm{sh}}) = (u', v', \gamma')$ (weight $2u$, where $u' := \frac{1}{2}$). Because $\nu_{\mathcal{E}}^\sharp(\alpha) \le \max(1,\alpha)$ for all $\alpha \ge 0$, we have $F_2(P') \le \max(-\frac{d-3}{4} - \frac{d-1}{2}v',\, \frac{1}{2} - dv' - \gamma') < 0$ (since $d \ge 3$ and $\gamma_{\mathrm{sh}} > u - dv$). If $v < u$, then $u' + v' < 1$ and the $u = \frac{1}{2}$ case of the second regime yields $\lesssim 1$; if $u = v < \frac{1}{2}$, then $P' = (\frac{1}{2}, \frac{1}{2}, \gamma')$ satisfies $u' + v' = 1$ and $F_1(P') = F_2(P') < 0$, so the first regime ($u + v \ge 1$) yields $\lesssim 1$.

Finally, when $u < \frac{1}{2}$ and $d = 2$, shoot the ray $t \mapsto t(u,v,\gamma_{\mathrm{sh}})$ ($t \ge 1$) until it hits either $u_0 = \frac{1}{2}$ or $F_2 = 0$ at $(u_0,v_0,\gamma_0)$. If it hits $u_0 = \frac{1}{2}$ with $F_2(\frac{1}{2}, v_0, \gamma_0) < 0$, the first two regimes ($u + v \ge 1$ and $u \ge \frac{1}{2}$, $u + v < 1$) apply and yield $\lesssim 1$ upon interpolating with $(0,0,0)$.

If instead the ray hits $u_0 = \frac{1}{2}$ with $F_2(\frac{1}{2}, v_0, \gamma_0) = 0$, then Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-strong} (when $v_0 < \frac{1}{2}$) or Lemma~\ref{lem:q-ftc}\textup{(b)} (when $v_0 = \frac{1}{2}$), combined with~\eqref{eq:loc-cov} at $c = \alpha_2^{\mathrm{pw}}(\frac{1}{2}, v_0, \gamma_0)$ and interpolated with $(0,0,0)$, directly yields the required $O_\varepsilon(2^{\ell\varepsilon})$ strong-type bound.

Otherwise the ray hits $F_2 = 0$ at $(u_0,v_0,\gamma_0)$ with $u_0 < \frac{1}{2}$, $\gamma_0 \in (u_0 - 2v_0, 0)$, $\alpha_0 := \alpha(u_0,v_0) > 0$, and $\nu_0 := \nu_{\mathcal{E}}^\sharp(\alpha_2^{\mathrm{pw}}(u_0,v_0,\gamma_0)) = \nu_{\mathrm{crit}}(u_0,v_0) \le 1$. Set $r_\star := 2^{-m}$ and cover $A_{-m} \subset B(0, 2 r_\star)$ by $O(1)$ balls of radius $r_\star$. By~\eqref{eq:loc-cov} with $c = \alpha_2^{\mathrm{pw}}(u_0,v_0,\gamma_0) > \alpha_0 > 0$ and $\widetilde{A}_0 := 6 A_{\mathcal{E}}(c, \eta_\varepsilon) \ge 1$, we have $\Lambda_{2^{-k}}^{(E_{m,\mu})}(\alpha_0) \le \widetilde{A}_0 r_\star^{|\gamma_0|/v_0} 2^{k(\nu_0 + \eta_\varepsilon)}$ for all $2^k > r_\star^{-1}$.

Applying Proposition~\ref{prop:2d-extension}\textup{(b)} on each covering ball with $A_0 := \widetilde{A}_0 r_\star^{|\gamma_0|/v_0}$ (so $A_0^{v_0} = \widetilde{A}_0^{v_0} 2^{m\gamma_0}$ cancels $2^{-m\gamma_0}$ identically) and interpolating via off-diagonal Marcinkiewicz interpolation~\cite[Theorem~1.4.19]{Grafakos2014} with the trivial $L^\infty \to L^\infty$ bound at $(0,0,0)$ yield the uniform strong-type bound
\[
2^{-m\gamma_{\mathrm{sh}}} \big\|\one_{A_{-m}} M_{E_{m,\mu}}^{\Sigma,\Gamma_R,(\delta)}\big\|_{L^p \to L^q}
\;\lesssim_\varepsilon\; \delta^{-\varepsilon} \qquad \Big(\delta \in \Big(0, \frac{1}{2}\Big]\Big).
\]

To transfer this to $M_{E_{m,\mu}}^{\Sigma,\Gamma_R,\ell}$, split the convolution kernel $\check{\chi}_\ell(w)$ into dyadic annuli $|w| \sim 2^{n-\ell}$ and use $|\check{\chi}_\ell(w)| \lesssim_N 2^{2\ell}(1 + 2^\ell|w|)^{-N}$. The small-annulus range $2^{n-\ell} \le \frac{1}{2}$ is dominated by $\sum_{2^{n-\ell} \le 1/2} 2^{-n(N-2)} M_{E_{m,\mu}}^{\Sigma,\Gamma_R,(2^{n-\ell})}$, yielding $\lesssim_\varepsilon 2^{\ell\varepsilon}$.

For the large-annulus tail $|w| > \frac{1}{2}$, we have $|\check{\chi}_\ell(w)| \lesssim_N 2^{-(N-2)\ell}|w|^{-N}$, so the tail maps $L^p \to L^\infty$ with norm $\lesssim_N 2^{-(N-2)\ell}$ and contributes $O_N(2^{-m(\gamma_{\mathrm{sh}} + 2v) - (N-2)\ell}) = O(1)$ on $A_{-m}$ (as $\gamma_{\mathrm{sh}} + 2v > u > 0$). Summing over $\ell \ge 0$ against $2^{-(2d+10)|j-\ell|}$ proves~\eqref{eq:lower-half-piece} and hence~\eqref{eq:lower-half-target}.

\emph{Borderline linear origin-touching $\Gamma(t) = -t\omega_0$~\textup{(iii)}.} Translating by $-\omega_0$ makes $\Sigma' := \Sigma - \omega_0$ an admissible hypersurface with $0 \in \Sigma'$ and $A_t^\Sigma f(x - t\omega_0) = A_t^{\Sigma'} f(x)$. Rotate $\R^d$ so the inward unit normal to $\Sigma'$ at $0$ is $e_d$ ($\Omega_{\Sigma'} \subset \{y_d > 0\}$), parameterizing $\Sigma' \cap \{|y'| < 2^{-r_0+2},\, y_d < c_1\}$ as $(s', \psi(s'))$ with $\psi(0) = 0$, $\nabla\psi(0) = 0$, $\nabla^2\psi \ge \kappa_0 I_{d-1} > 0$, and osculating paraboloid $\psi_\infty(u') := \frac{1}{2}\langle \nabla^2\psi(0)u', u'\rangle$.

Partition $\Sigma' \setminus \{0\} = \Sigma_{\mathrm{far}} \sqcup \bigsqcup_{r \ge r_0} \Sigma_r$ where $\Sigma_r := \{2^{-r} \le |s'| < 2^{-r+1}\}$. Smoothly depressing $\psi$ below $0$ inside $\{|s'| < 2^{-r_0}\}$ while preserving strict convexity embeds $\Sigma_{\mathrm{far}}$ into an admissible hypersurface $\widetilde{\Sigma}_{\mathrm{far}} = \partial\widetilde{\Omega}_{\mathrm{far}}$ enclosing the origin ($0 \in \widetilde{\Omega}_{\mathrm{far}}$), handled by the strictly $\Sigma$-timelike case of part~\textup{(d)(iii)} at $\Gamma \equiv 0$.

Because $\Sigma'$ touches $0$ quadratically, isotropic rescaling fails to keep curvature uniform near $0$, whereas a parabolic dilation commutes with every scalar dilation $t \in \mathcal{E}$ and magnifies each dyadic cap $\Sigma_r$ onto an $O(1)$-separated annulus of the osculating paraboloid. Accordingly, on each $\Sigma_r$ ($r \ge r_0$), introduce
\[
D_r(X', X_d) := (2^{-r} X',\, 2^{-2r} X_d), \qquad \det D_r = 2^{-r(d+1)}.
\]
Setting $x = D_r X$ and $\omega' = (2^{-r} u', \psi(2^{-r} u'))$ yields $x + t\omega' = D_r(X + t\tilde{\omega})$ with $\tilde{\omega} = (u', \psi_r(u'))$, where
\[
\psi_r(u') := 2^{2r}\psi(2^{-r} u') = \psi_\infty(u') + O_{C^m}(2^{-r}) \qquad (|u'| < 3).
\]

Pick smooth radial cutoffs $\zeta, \eta \in C_c^\infty(\R^{d-1})$ with $\zeta \equiv 1$ on $|u'| \le 2.1$, $\supp\zeta \subset \{|u'| < 2.4\}$, $\eta(0) = 1$, and $\supp\eta \subset \{|u'| < 1\}$, fix $\varepsilon_0 \ll \kappa_0$, and modify $\psi_r$ smoothly inside $|u'| < 2.4$ via
\[
\widetilde{\psi}_r(u') := \zeta(u')\psi_r(u') + (1 - \zeta(u'))\psi_\infty(u') - \varepsilon_0\eta(u').
\]
This extends $\Sigma_r$ to closed strictly convex hypersurfaces $\widetilde{\Pi}_r = \partial\widetilde{\Omega}_r$ with $B(0, \frac{1}{2}\varepsilon_0) \subset \widetilde{\Omega}_r$, converging to a fixed admissible $\widetilde{\Pi}_\infty$ in $C^\infty$, so all analytic constants are uniform in $r \ge r_0$, while $d\sigma_{\Sigma'}|_{\Sigma_r} \le C_\Sigma 2^{-r(d-1)} d\sigma_{\widetilde{\Pi}_r}$. Because $2^{-2r}|Z| \le |D_r Z| \le 2^{-r}|Z|$ implies $|D_r X|^\gamma |D_r Y|^{-\gamma} \le 2^{-r\gamma}|X|^\gamma |Y|^{-\gamma}$ for $\gamma \le 0$, changing variables by $D_r$ yields
\[
\big\|\mathcal{M}_{\mathcal{E}, d(u-v)}^{\Sigma_r}\big\|_{L^p(|x|^{p\gamma}) \to L^q(|x|^{q\gamma})}
\;\le\; C_\Sigma\, 2^{-r\theta_0} \sup_{s \ge r_0} \big\|\mathcal{M}_{\mathcal{E}, d(u-v)}^{\widetilde{\Pi}_s}\big\|_{L^p(|X|^{p\gamma}) \to L^q(|X|^{q\gamma})},
\]
with $\theta_0 := \gamma + (d-1) - (d+1)(u - v) = (\gamma - (u - dv)) + (-E_3(u,v) + \beta_{\mathcal{E}} v) > 0$ throughout $[\Int(\mathcal{W}(\mathcal{E})) \cup \RelInt(\mathcal{W}(\mathcal{E}) \cap \{u = v\})] \cap \{\gamma \le 0\}$. Summing over $r \ge r_0$ proves full-body closure for $\Gamma(t) = -t\omega_0$.

\emph{Cantor-packing sub-shell counterexample~\eqref{eq:cantor-wedge}.} Rotate $\Sigma$ so that a point $\omega_0 = (0, h_0)$ attaining $\max_\Sigma |\omega|$ has outward unit normal $e_d$ and height $h_0 = M_\Sigma$. Fix $\beta, \kappa \in (0,1)$, set $\lambda := 2^{-1/\beta}$ in $(0,\frac{1}{2})$, and choose $\eta := \min(\frac{1}{8}, \frac{\kappa r_{\min}}{8 h_0})$.

Let $E_\beta \subset [1+\eta, 1+2\eta]$ be the symmetric Cantor set of contraction ratio $\lambda$, so generation $r \ge 1$ consists of $K = 2^r$ closed intervals $I_\nu = [a_\nu, a_\nu + \ell_r]$ of length $\ell_r := \eta\lambda^r =: 2^{-m_r}$ (with $2^r \sim 2^{\beta m_r}$), and set $\mathcal{E} := \bigcup_{n \in \Z} 2^n E_\beta$ (obeying $\nu_{\mathcal{E}}^\sharp(\alpha) = \max(\beta,\alpha)$).

To pack $K = 2^r$ disjoint tangential columns of radius $w_r \sim 2^{-j_r/2}$ inside the annular region $\{|z'| \sim \ell_r\} \subset \R^{d-1}$ without overlapping, we require the volume balance $K w_r^{d-1} \sim \ell_r^{d-1}$, i.e., $2^{m_r\beta - j_r\frac{d-1}{2}} \sim 2^{-m_r(d-1)}$. Accordingly, put $t_{\mathrm{mid}} := 1 + \frac{3}{2}\eta$, $j_r := \lceil 2 m_r(1 + \frac{\beta}{d-1})\rceil$, and $w_r := c_2 2^{-j_r/2}$.

Because $K w_r^{d-1} \sim c_2^{d-1} 2^{m_r\beta - m_r(d-1+\beta)} = c_2^{d-1}\ell_r^{d-1}$, for sufficiently small $c_2 = c_2(\Sigma, d) > 0$ we can pack $K = 2^r$ centers $b_1,\dots,b_K$ in $\{2 r_{\max}\ell_r \le |z'| \le 4 r_{\max}\ell_r\} \subset \R^{d-1}$ with $|b_\nu - b_{\nu'}| \ge 8 w_r$ ($\nu \ne \nu'$). Define $\Gamma^{(r)}(t) := (-b_\nu, (t_{\mathrm{mid}} - a_\nu)h_0)$ on each $I_\nu$, interpolating affinely across the gaps (which all have length at least $\frac{1-2\lambda}{\lambda}\ell_r$, keeping the Lipschitz constant uniformly bounded in $r$, and $|\Gamma^{(r)}(t)| \le \eta h_0 < \kappa r_{\min} t$ for all $r \ge r_0$).

Glue across dyadic scales by setting $\Gamma(2^n\tilde{t}) := 2^n\Gamma^{(n)}(\tilde{t})$ on $2^n E_\beta$ ($n \ge r_0$), $\Gamma \equiv 0$ on $[0, 2^{r_0}]$, and interpolating affinely across inter-scale gaps. This produces a globally $L$-Lipschitz map $\Gamma$ satisfying $\Gamma(0) = 0$ and $\rho_\Sigma(-\Gamma(t)) \le \kappa t$.

At scale $2^r$ (rescaled back to $R = 1$), test $f_r := \one_{U_r}$ on the flat slab $U_r := \{|y'| \le 2 w_r,\, |y_d - t_{\mathrm{mid}} h_0| \le 2^{-j_r}\}$ ($|y| \sim 1$, $|U_r| \sim 2^{-j_r\frac{d+1}{2}}$). For each $\nu$ and each $C 2^{-j_r}$-separated $t \in E_\beta \cap I_\nu$, the curvature drop of $t\Sigma$ across radius $w_r = c_2 2^{-j_r/2}$ is $O(c_2^2 2^{-j_r}) \le \frac{1}{4} 2^{-j_r}$, so on the slab
\[
\Omega_{\nu,t} := \big\{(b_\nu + z',\, (a_\nu - t)h_0 + \eta_d) : |z'| \le c_3 2^{-j_r/2},\; |\eta_d| \le c_3 2^{-j_r}\big\}
\]
we have $|x| \sim \ell_r = 2^{-m_r}$ and $A_t^\Sigma f_r(x + \Gamma^{(r)}(t)) \gtrsim 2^{-j_r\frac{d-1}{2}}$. The slabs $\Omega_{\nu,t}$ are pairwise disjoint (by $|b_\nu - b_{\nu'}| \ge 8 w_r$ across $\nu$ and $h_0|t - t'| \ge C 2^{-j_r}$ within $I_\nu$), so their union $\Omega_r$ has measure $\sim 2^{j_r\beta} \cdot 2^{-j_r\frac{d+1}{2}}$. The restricted weak-type ratio therefore satisfies
\[
\frac{\||x|^\gamma \mathcal{M}_{V_{\Gamma^{(r)}}}^{*,\Sigma} f_r\|_{L^{q,\infty}}}{\||y|^\gamma f_r\|_{L^{p,1}}}
\;\gtrsim\; 2^{-m_r\gamma}\, 2^{j_r\big(-\frac{d-1}{2} + \frac{d+1}{2}(u-v) + \beta v\big)}
\;\sim\; 2^{m_r\big[-\gamma + 2v\big(1 + \frac{\beta}{d-1}\big)(\beta - \nu_{\mathrm{crit}}(u,v))\big]},
\]
which diverges as $r \to \infty$ whenever~\eqref{eq:cantor-wedge} holds. At $Q_{2,\beta}$, the right-hand side of~\eqref{eq:cantor-wedge} equals $-(d - 1 - \beta)$, exceeding the lower boundary $\gamma_{\min}(Q_{2,\beta}) = -\frac{(d-1)^2}{d-1+\beta}$ of $\mathcal{W}(\mathcal{E})$ by $\frac{\beta^2}{d-1+\beta} > 0$.
\end{proof}

\section*{Verification and Acknowledgments}
The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject.

\end{document}